\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\ifdefined\XeTeXversion
  \usepackage{unicode-math}
\fi
\usepackage{microtype}
\usepackage[textwidth=162mm,top=25mm,bottom=27mm,footskip=13mm]{geometry}
\usepackage{booktabs,tabularx,upquote}
\usepackage[hidelinks,bookmarksnumbered,pdflinkmargin=0.25pt]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\hypersetup{
  pdftitle={Tight Adaptive UC-NIZK and Commitments without Erasures from Polynomial-Modulus Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Adaptive quantum security with classical honest interfaces and a local CRS},
  pdfkeywords={UC-NIZK, UC-MCOM, plain LWE, quantum security, tight reductions}
}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newsavebox{\signorder}
\title{Tight Adaptive UC-NIZK and Commitments without Erasures from Polynomial-Modulus Plain LWE}
\author{Qian Peng\thanks{Sole corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
Without erasures, a simulator must explain a proof it sent before learning
the witness. When a corrupt sender's proof requires a new ideal input, the
simulator must extract at acceptance, without waiting for another message.
We achieve both under one reusable, locally simulatable
common reference string. From decisional Plain LWE we construct adaptive
UC-NIZK for NP and multiple string commitments with full opening (UC-MCOM),
without a classical or quantum random oracle (0-QROM). The malicious quantum
adversary and environment may share entangled auxiliary input independent of
fresh setup and challenge coins. They may exchange quantum information;
honest interfaces and authenticated transport are classical.
For equivocation we give conditional samplers for shared opening seeds and
the raw bits of delayed encryptions. For extraction we test individual gates
on a shared array of encrypted wires. In the
extracting-key middle experiment, acceptance despite a failed test forces
supported openings to one valid witness, recoverable from that row alone.
This keeps the decoding margin independent of the gate count at one modulus \(q=\widetilde{O}(n^5)\)
in the secret dimension \(n\), at the cost of large polynomial proofs.
The straight-line reduction uses one classical challenge, one copy of the
auxiliary state and one execution. Its multiplicative loss \(K=32\) is
independent of the session count; a separate statistical term is negligible.
\end{abstract}

\section{Extraction and equivocation under one reference string}\label{sec:result}

For an honest commitment the ideal service reveals only the length of the
string. From that length the simulator must produce a vector of columns
and a proof that they have a valid opening. For a corrupt sender the flow
of information is reversed. At the first acceptance requiring a new ideal
input, the simulator owes the service a string. The sender need never open.

Even an honest opening leaves a question about the proof. If the sender is
corrupted next, its raw coins must reproduce the proof with the very seeds
already sent at opening. The quantum environment can interleave these demands
across sessions and retain its state throughout. One straight-line simulator
must both extract and equivocate without restarting the interaction.
In the stronger experiment of Section~\ref{sec:experiments}, the
recipient of the coins can even submit an altered proof of the same statement
for extraction. The ordered service allows no such second initialization of
a completed phase.

We prove joint universal composability (UC) for two classical protocols without
erasures or random oracles. An NP proof or commitment takes one message and a
full opening takes one more. Honest correctness and real-key proof soundness are
perfect. The public parameters bound neither the session count nor the NP circuit
size. The running times are polynomial but large.

Section~\ref{sec:experiments} gives the separate guarantee of stateless extraction
on fresh proof \emph{pairs}, even after exposure. It permits simulations of false
statements without exposure. Neither ideal service needs a false input.

\newpage
\begin{theorem}[Joint adaptive UC security]\label{thm:uc}
In the authenticated local common reference string (CRS) model specified
below, the protocols of Section~\ref{sec:uc} jointly realize the multi-session
UC-NIZK and UC-MCOM services under adaptive corruption without erasures.
Let \(p_{\mathrm{ideal}}\) and \(p_{\mathrm{real}}\) denote the probabilities
that the environment outputs one in the two executions.
For every malicious quantum polynomial-time adversary there is one straight-line quantum
polynomial-time simulator working for every quantum polynomial-time environment. For each
such comparison there is one decision algorithm \(\mathcal{B}\) such that, on the same
auxiliary input,
\begin{equation}\label{eq:bound}
  \left|p_{\mathrm{ideal}}-p_{\mathrm{real}}\right|
  \le 32\,\operatorname{Adv}^{\mathrm{LWE}}_{n,q}(\mathcal{B})
  +2^{20} S^3 2^{-\rho}.
\end{equation}
Here \(n\) is the actual LWE secret dimension, \(q=\widetilde{O}(n^5)\),
\(\rho=\Theta(\log^2 n)\), and \(S\) is a polynomial resource bound specified in
Section~\ref{sec:loss}. The assumption is ordinary decisional LWE for one uniform secret
and centered binomial errors of variance \(n^2/2\), against quantum algorithms with the
same auxiliary-input convention. The challenge is classical. The reduction receives one
challenge and one copy of the input state, starts the interaction once and never rewinds.
Its code is uniform given the machines and polynomial bounds. There is no guess of an
attacked session, party, gate, statement, exposure time or advantageous sign. Tightness
refers to advantage, with polynomial time overhead.

\end{theorem}

An exposed tape can replay every public byte and still have a distribution
different from that of an honest tape. The additive term in \eqref{eq:bound}
covers statistical comparisons of this kind. Averaging the signed decision
gaps is exact. For gaps at least as large as the statistical allowance,
Corollary~\ref{cor:threshold} gives a purely multiplicative bound by changing
only how the driver is selected.

\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.205\linewidth}>{\raggedright\arraybackslash}p{.315\linewidth}@{}}
\toprule
Work & Security and interface & Setup / oracle & Modulus and loss or other cost \\
\midrule
This work & Quantum adaptive UC; NP and full strings, no erasures
 & Local reusable CRS; no RO or QROM
 & \(q=\widetilde O(n^5)\); \(32\operatorname{Adv}+\varepsilon\).
 Pure factor 32 for gaps \(\ge\varepsilon\) with the retry selector. \\
Prior release~\cite{PW} & Classical adaptive UC; NP and full strings, no erasures
 & Local reusable CRS; no RO or QROM
 & \(q=b_0^{4096}\) projected to \(p=b_0^{256}\);
 \(32\operatorname{Adv}+2^{20}S_{\rm old}^3 2^{-n}\). \\
Companion~\cite{PWCoherent} & Quantum NIZK games; classical requests, no UC tape interface
 & Single CRS option; no RO or QROM
 & Default \(q=\widetilde O(n^5)\); ZK \(4\), strong simulation extraction \(3\), plus respective errors. \\
\midrule
CF~\cite{CF} & Adaptive UC bit commitment & Reusable CRS & One message per phase. \\
CSW20~\cite{CSW20} & Adaptive UC strings & CRS variant & \(O(\kappa)\) bits sent for \(\mathrm{polylog}(\kappa)\) bits. \\
Xagawa~\cite{Xagawa} & Adaptive UC, no erasures & Reusable CRS & Noninteractive lattice bit commitment. \\
CLOS~\cite{CLOS} & Adaptive UC computation & CRS & Two or more parties. \\
CSW22~\cite{CSW22} & Triply adaptive UC NIZK & CRS & LWE option; multiple instances. \\
LR~\cite{LR} & Adaptive UC NIZK of knowledge & Global RO & Polylogarithmic repetitions. \\
CC~\cite{CC} & Succinct UC vectors & RO, also global & Coordinate openings. \\
\bottomrule
\end{tabularx}
\smallskip

\raggedright
Both versions (here and in~\cite{PW}) use one run, \(K=32\), absolute decision gap and centered binomial variance
\(n^2/2\), with separate resource bounds; \(\varepsilon=2^{20}S^3 2^{-\rho}\),
\(b_0=2^{16+\lceil\log_2 n\rceil}\). Reference~\cite{PWCoherent} uses Gaussian or centered binomial noise
at default width \(\Theta(n^2)\) and maxima of test advantages (single-test variant
in~\cite[Sec.~9]{PWCoherent}). Its signing and qCCA2 losses, 3 and 8, are separate.
From CF onward the last column gives scope or cost in the cited model, not a
comparable joint UC modulus or loss; \(\kappa\) is the security parameter of~\cite{CSW20}.
\end{minipage}
\medskip

\paragraph{What the extractor can read.}
The simulator remembers which proofs it sent and whose tapes it disclosed.
The extractor sees none of this history. It tries two routes in a fixed
order. This division builds on version 1.0.0~\cite{PW}. What matters for
recovery is which parts of a proof can change after disclosure.

If the prefix recurs but the selection digest changes, the certificate must
open a previously unselected position. At exposure the simulator filled that
position with encryptions of the witness. At the first differing bit it is
the \emph{exact stored opening}, not an arbitrary opening of the same entry,
that lets the extractor recover the witness. The proof accounts separately
for a substitution and for a submission before exposure.

For a new digest the other route uses a failed test of a signature.
We express signature verification as local gate tests on \emph{one shared array}
of encrypted wires. Every test has a vector and a row encrypting the whole witness.
In the extracting-key middle experiment, acceptance with a failed test gives
supported openings of all rows to the same valid witness. Decrypting just
the failed row suffices. More gates mean more rows, not a larger decryption
margin.

The converse problem is to explain the coins of these rows and of the proof
that binds them together. Sums of uniform boxes let us control the parity
that hides a witness bit. For a seed shared by several proof responses, a
slightly enlarged proposal box lets us invert with all the mask likelihoods
present. Neither argument needs a large power gap between two moduli. We
compare the resulting tapes jointly with the quantum execution in which the
environment chooses when to see them.

\subsection{Relation to the literature}

\paragraph{Adaptive commitments.}
In the UC framework of Canetti~\cite{Canetti}, Canetti and
Fischlin~\cite{CF} gave reusable-CRS commitments with adaptive security
without erasures. Canetti, Lindell, \mbox{Ostrovsky} and Sahai
(CLOS)~\cite{CLOS} developed general adaptively secure computation in the
CRS model. Canetti, Sarkar and Wang~\cite{CSW20} already obtain adaptive
noninteractive \emph{string} UC commitments in the CRS model and discuss
sharing the reference string. Xagawa~\cite{Xagawa} obtains noninteractive
UC \emph{bit} commitment from lattices as an application of pseudorandom
and obliviously samplable encryption. In particular, erasure-free adaptive
lattice commitment is not itself our novelty. Our MCOM service manages many
strings, each opened in full. Canetti and Chen~\cite{CC} instead study
succinct commitments and vector commitments in random-oracle settings,
including a global oracle. We provide neither coordinate openings nor a
succinctness guarantee.

\paragraph{Adaptive proofs.}
Groth, Ostrovsky and Sahai~\cite{GOS} discuss honest prover state
reconstruction and UC security against adaptive corruption without erasures.
Their nonadaptive computational soundness formulation for the perfect
NIZK argument fixes the false statement independently of the CRS. One
should distinguish adaptive corruption from adaptive statement choice.
The triply adaptive UC NIZK of Canetti, Sarkar and Wang~\cite{CSW22}
treats multiple instances, adaptive statements and adaptive corruptions,
with an LWE option. It uses a noninteractive commitment functionality and
a compiler based on correlation intractability. Lysyanskaya and
Rosenbloom~\cite{LR} obtain adaptive UC proofs of knowledge from
\(\Sigma\)-protocols for linear function families satisfying their adaptivity
condition, using a straight-line compiler preserving that condition in the
global random-oracle model. Our setup is local and
simulatable, and the protocol makes no oracle queries.

\paragraph{Quantum comparisons.}
Unruh~\cite{Unruh} develops quantum UC and proves a lifting theorem for
statistical classical UC security. It does not supply our computational
security claim. Hallgren, Smith and Song~\cite{HSS} develop computational
quantum comparisons for classical protocols and analyze CLOS-style
constructions using simple hybrids, with static corruption. Here the
adversary can decide to corrupt after seeing the transcript and can keep
quantum memory while examining the disclosed tapes. We therefore compare
the quantum states on classical histories directly. Lu and Pappu~\cite{LP}
give a barrier for adaptively sound \emph{statistical} NIZK for NP-complete
languages, assuming post-quantum one-way functions secure against quantum
advice. It concerns quantum black-box reductions to falsifiable assumptions
with only classical queries to the adversary. Only certain
intermediate distributions in our proof are statistically close. The
overall simulation guarantee is computational.

\paragraph{Lattice NIZK and preimage sampling.}
We use the plain decisional learning-with-errors problem (LWE) in the
tradition of Regev~\cite{Regev}. The gadget structure of
\eqref{eq:trapdoor} comes from the lattice trapdoor methodology of
Micciancio and Peikert~\cite{MP}. Peikert and Shiehian~\cite{PS} give NIZK
for NP from Plain LWE via correlation-intractable hashing. Champion and
Wu~\cite{CW} give a different route from noninteractive batch arguments,
a local pseudorandom generator and dual-mode commitments. Waters, Wee and
Wu~\cite{WWW} develop shifted multi-preimage sampling and dual-mode
hidden-bits NIZK with polynomial modulus-to-noise ratio. Polynomial-modulus
NIZK alone is therefore not the contribution here. We use a tilted joint
sampler for all differences sharing a seed, gate-local authorization and
an explicit fifth-power modulus calculation. The target is their combination
with full adaptive disclosure, the specified quantum environment and the
single-execution loss in \eqref{eq:bound}. We claim no priority for the
constituent primitives. All estimates and reductions needed here are proved
below; the references provide context, not additional assumptions.

\subsection{Interfaces}

All sessions of the family share one local CRS functionality. It gives
everyone, including the adversary, the same sampled public string. In the ideal comparison
the simulator supplies its emulation. There is no independently observable global copy. No
setup private data belong to any party. The ideal services know the intended relation and
instance conventions. A caller cannot change the verification algorithm or substitute
keys.

The malicious adversary and environment may communicate quantum information, have
arbitrary private quantum memory, use entangled auxiliary input of polynomial size, and
act adaptively throughout. The environment includes any reference and the final
two-outcome measurement. The initial state is independent of fresh setup and challenge coins. All
ports of classical machines, including setup, honest parties, ideal services, corruption
commands and authenticated transport, measure incoming strings in the computational basis
and send classical strings. The parties' histories are classical. A corrupt party can be
an arbitrary quantum machine. There is no requirement that the environment or the
adversary be measured between activations. As usual the auxiliary-input quantifier in
\eqref{eq:bound} passes to the LWE distinguisher. If arbitrary quantum advice is allowed
in the comparison, the assumption must cover that advice.

\paragraph{Authenticated delivery and corruption.}
The public transport authenticates endpoints. Sending is visible at enqueue. The adversary
can suppress, delay and interleave arbitrarily, with immutable sends and ordering within a
directed instance, even across a corruption. Suppression means indefinite non-delivery,
not deletion from the queue. A later send cannot overtake an earlier pending send in that
directed instance, even if the sender is subsequently corrupted. Duplicate deliveries may
be allowed. Honest local computation and enqueue are atomic. Ideal notifications use the
same scheduling rule. Section~\ref{sec:delivery} gives a matched variant for reordering.
Corruptions are adversary actions between activations, permanent, revealing the whole
local state, including inputs, all raw fair bits, intermediates, outputs and retained
failed or duplicate operations. The ideal simulator learns the corrupted party's own
history including earlier private inputs. Corrupting the recipient alone reveals no
additional private sender history. The statement, declared length or opened value
already visible at that interface is not withheld. The simulator controls the
ideal interface of corrupted parties and supplies their
simulated states to the adversary. The environment has no separate read access to a
service's internal records. A party may have many roles. Private local invalid operations
have no public output. Activation and delivery interfaces have the same timing convention
in both worlds, without leakage of running times or private work. An adversary can cease
acting, leaving pending deliveries suppressed.

\paragraph{Ideal services.}
An instance has identifier \(I=(\mathrm{version},\mathrm{kind},\mathsf{sid},\mathsf{ssid},P,V)\) with separate
kinds for proofs and commitments and distinct operation codes. The ideal services
authenticate the caller, keep one record per \(I\), and ignore invalid calls and duplicate
initializations. At issue they leak the indicated notification to the adversary and queue
it for the recipient. Delivery gives that notification as the honest output. A corrupt
recipient controls its own output.

\begin{itemize}
\item \(\mathcal{F}_{\mathrm{NIZK}}\) accepts \((I,x,w)\) from \(P\) only for a valid NP
  instance and witness. It stores the input and issues \((\mathrm{proof},I,x)\). This check
  includes corrupt senders. There are no ideal proof bytes.
\item \(\mathcal{F}_{\mathrm{MCOM}}\) accepts \((I,b)\) from \(P\), stores the string and
  issues \((\mathrm{receipt},I,|b|)\). The first valid open call from \(P\) issues
  \((\mathrm{opened},I,b)\) after the receipt. No new value can be supplied at open. Fixed
  public lengths can be implicit.
\end{itemize}

Each \(I\) has two initially empty phase registers. A valid call advances
issue and enqueues the notification. Its delivery advances the recipient's register.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Prior phase & Operation & Next phase & Notification / honest output \\
\midrule
Empty & Prove & Proved (final) & \((\mathrm{proof},I,x)\) \\
Empty & Commit & Committed & \((\mathrm{receipt},I,|b|)\) \\
Committed & Open & Opened (final) & \((\mathrm{opened},I,b)\) \\
\bottomrule
\end{tabular*}
\end{center}
\noindent
An open can queue behind an undelivered receipt. Delivery consumes only that
item once, not the record or history. Delay consumes nothing. Invalid calls
neither advance nor enqueue. Section~\ref{sec:uc} maps adversarial packets to calls.

\paragraph{Interactive running time.}\label{par:resources}
We charge the simulator for the lengths of ideal commitment notifications,
including the full declared message length \(\ell=|b|\), not just the bit
length of its binary encoding. Concretely the public length field of a
receipt can be \(1^\ell 0\), revealing only \(\ell\). A fixed or implicit
length carries the same charge. This gives the simulator the budget to
construct the commitment columns and proof before learning any message bit.
Time through any activation is polynomial in \(n\), the cumulative size of
inputs and notifications under this convention, and the number of
activations, including the cost of the fixed adversary it runs. The polynomial
for the online simulator does not depend on an environment's eventual traffic
bound. Section~\ref{sec:loss} uses a bound for a fixed comparison only.

\paragraph{Encodings and circuits.}
Each variable bit field \(v\) has encoding \(1^{|v|}0v\), with fixed tuple arities or an encoded
count. The initial run of ones specifies exactly how far to read. Lengths and indices
have unique unsigned encodings, residues have canonical bits, and finite intervals use
offsets of minimum fixed bit width. The parser rejects invalid codes, nonzero unused
padding, trailing bytes and wrong dimensions. Arrays have prescribed order.
Every parse used below is injective. The
statement \(Y\) binds \(I\), operation and actual instance, including the prescribed
commitment key, length and ordered columns for receipts. A pair means exact strings
\((Y,\Pi)\).

The Boolean circuit has explicit public and private input positions and must output
one. The private length is public. A polynomial-time NP test fits by checking length
padding and unrolling its bounded computation. A time-\(t\) machine visits only the input
cells and at most \(2t+1\) additional cells per tape. Each layer records state, symbols
and head flags. It reads symbols by OR over flagged cells, applies the finite transition
table, updates those cells and shifts the flags, leaving a halted configuration fixed.
Induction gives the prescribed computation with polynomially many fan-in-two gates.
This also gives uniform circuits for the fixed classical algorithms used later. Inputs
must have explicit sizes; an encoding that requests unrepresented exponentially large
arrays is rejected.

\subsection{How the quantum comparison is made}

An environment may decide whether to ask for a tape using quantum memory
correlated with the public proof. We therefore index the joint state only by
classical histories, including the private randomness of classical machines.
Each history labels a subnormalized density operator on all remaining quantum
registers. Its trace is the weight of the history. Each possible classical
outcome of a quantum activation has a completely positive, trace-nonincreasing
map; their sum, including termination, preserves trace. Equal incoming blocks
and equal rules give equal outgoing blocks by
linearity. On a fixed block of trace \(t\), changing an independent classical kernel from
\(p\) to \(p'\) costs at most \(t\Delta(p,p')\) in the final bit. Indeed after a draw
\(a\), all subsequent computation gives a number in \([0,1]\) on the normalized block
when its weight is positive. Summing against \(t(p_a-p'_a)\) gives the bound by the
positive differences. This also works for a joint
draw of public data and hidden classical tapes, with arbitrary later selective
disclosures. Zero-weight branches contribute zero.

For analysis we can expand histories to include true classical inputs and private
setup data when appropriate. For a reused key we sum a uniform fixed-key error over
the allowed calls and then average over the \emph{original} key law. For expected
distances depending on the key, the same argument applies conditional on that key
from the start. A selected history could bias the key distribution, so we do not
charge key exceptions conditional on that history.
A first-event decomposition uses equality of the subnormalized blocks up to the event.
These are identities of probabilities. No algorithm obtains a description, purification,
inverse, copy or second run of a quantum machine or its state.

\section{Parameters and elementary estimates}\label{sec:parameters}

The masks disclosed on corruption and the worst residual of a supported
opening must fit the same modulus. For integer \(n\ge2\) our parameters are
\[
  \begin{gathered}
    u=\lceil\log_2 n\rceil,\quad b_n=2^u,\quad
    f=2^{\lceil\log_2(1+u)\rceil},\quad \rho=f^2,\quad \delta=2^{-\rho},\\
    q=2^{128} b_n^5 f^{16},\qquad k=\log_2 q .
  \end{gathered}
\]
This is one modulus for \emph{all} components. We use \(d=n+1\) for proof and encryption
keys and \(d=n\rho\) for hashes. The local dimensions and error bound are
\[
  L=dk,\quad m=256L,\quad M=m+L,\quad D_s=nk,\quad h=n\rho k,
  \quad N=2^8 b_n f^3,\quad \eta=n f .
\]
An unsubscripted encryption or proof dimension uses \(d=n+1\). We write \(L_h=h\) for hash
dimensions. We have \(2\le f<2(1+u)\), \(1+u\le n\), \(k=128+5u+16\log_2 f\le128 f\), and
\(\rho\le4n(1+u)\le L\le N\) in both dimensions. Thus \(M\le2^9N\). The bounds for
short seeds, wide masks and delayed encryption are determined by
\begin{equation}\label{eq:scales}
  \begin{gathered}
    B=2^{16}N^2,\quad F=2^{32}NB f,\quad H=4 f F=2^{50}N^3 f^2,\\
    W=2^{16}N^3,\qquad C_{\max}=4N^2 .
  \end{gathered}
\end{equation}
Substitution of \(N=2^8 b_n f^3\) gives the following margins:
\begin{equation}\label{eq:margins}
  \begin{aligned}
  3M\eta H &\le 2^{61}N^4 n f^3\le 2^{93} b_n^5 f^{15}<q/4,\\
  11D_sL^2\eta &\le 11N^3\eta<q/2,\qquad m\eta<q/4,\\
  m\eta\rho(W-1+C_{\max}) &\le 2^{25}N^4 n f^3<q/4,\\
  T_c&=2^9 N B\eta,\qquad (2T_c+B)/q<1/2 .
  \end{aligned}
\end{equation}
The last two lines also use \(C_{\max}<W\) and \(B\le H\). These inequalities bound
worst-case integer sums, including adversarial openings. All lengths, even \(q,F^2\), are
polynomial in \(n\).

\subsection{Why the modulus can be smaller}

The earlier construction~\cite{PW} projected from \(q=b_0^{4096}\) to
\(p=b_0^{256}\), where \(b_0=2^{16+\lceil\log_2 n\rceil}\). It used a seed
bound of \(b_0^{32}\), a mask bound of \(b_0^{128}\), and a single path through
the entire signature verifier. The correction and delayed-coin bounds were
\(b_0^{530}\) and \(n b_0^{1600}\). Substituting a fifth-power modulus in
that argument would invalidate both the divisibility step and the worst-case
decoding bounds. An estimate on typical honest coins cannot justify
extraction from arbitrary accepted integers. This is a limitation of that
argument, not a general lower bound.

Here \(n\le b_n<2n\) and \(1+u\le f<2(1+u)\). Thus the single modulus is
\(q=\widetilde{O}(n^5)\) at the actual secret dimension, with no projection.
Table~\ref{tab:scales} explains which dimensions multiply in the largest
residual. Equations~\eqref{eq:scales} and~\eqref{eq:margins} give the
unsuppressed bounds.

\begin{table}[htbp]
\centering
\small
\caption{Upper scales, omitting absolute constants and logarithmic factors.}
\label{tab:scales}
\medskip
\begin{tabularx}{\linewidth}{@{}lc>{\raggedright\arraybackslash}X@{}}
\toprule
Quantity & Scale & Reason \\
\midrule
Widths and digit lengths & \(n\) & Hash height \(n\rho\), with \(\rho=\Theta(\log^2 n)\). \\
Genuine residual \(\eta\) & \(n\) & Clip only at setup and charge the binomial tail. \\
Short side \(B\) & \(n^2\) & Extend by \(L\) per coordinate with small \(mL/B\). \\
Wide bound \(H\) & \(n^3\) & At most \(3L\) mask likelihoods per coordinate. \\
Correction \(C_{\max}\) & \(n^2\) & At most three residual scans per test. \\
Delayed box side \(W\) & \(n^3\) & One block overlaps its translate in all \(m\) coordinates. \\
Opening residuals & \(n^5\) & Width times residual times wide or summed box bound. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Representations and the error distribution}
Write \([y]\) for the \(L\) little-endian bits of a column \(y\in\mathbb{Z}_q^d\), by
coordinate. The gadget \(G\) has the columns \(2^i e_j\) in this order, so \(G[y]=y\). Put
\(v=(q/2)e_d\). In the circular norm \(|a|_q\) we decode to the nearest of \(0,q/2\), with
ties going to zero. A bit shift by \(v\) adds modulo two.

For \(t\) a positive integer let
\[
  \chi_t(j)=2^{-2t}\binom{2t}{t+j}
\]
with zero mass outside \([-t,t]\). This is the weight of \(2t\) independent fair bits
minus \(t\). Its moment generating function is \(\cosh(x/2)^{2t}\le \exp(tx^2/4)\) by
\((2i)!\ge2^i i!\). Markov's inequality at \(x=2r/t\) and symmetry give \(\Pr(|j|\ge
r)\le2e^{-r^2/t}\). Within \([-J,J]\), \(J\le t/2\), the absolute log mass change per step
is at most \(4J/t\). Indeed the adjacent ratio is \((t-j)/(t+j+1)\), and either direction
is bounded by \((t+J)/(t-J)\). Here and below unmarked logarithms of mass ratios are
natural.

\paragraph{Assumption and actual matrices.}
In LWE, the responses to independent uniform \(a_i\in\mathbb{Z}_q^n\) are \(s^Ta_i+e_i\).
They share a single uniform secret \(s\in\mathbb{Z}_q^n\) and have independent errors
\(e_i\sim \chi_{n^2}\). In the other
experiment the responses are independent uniform. Write
\(g(\mathcal{B})=\Pr[\mathcal{B}(\mathrm{LWE})=1]-\Pr[\mathcal{B}(\mathrm{uniform})=1]\)
and \(\operatorname{Adv}=|g|\). A genuine matrix uses the full columns with responses as
last coordinates, replacing any error outside \([-\eta,\eta]\) by zero at setup. This
costs at most \(2e^{-\rho}\le\delta\) per column when embedding plain LWE, by agreement
except on the tail. The secret row \(t_s^T=(-s^T,1)\) gives residuals of norm at most
\(\eta\) on every generated key. Fresh genuine keys have independent secrets except for
explicitly shared groups of columns. Neither a short secret nor an additional hardness
assumption is used.

\subsection{Statistical distance and binary hashing}
For finite laws write \(\Delta(p,p')=\frac12\sum|p_i-p'_i|\), the sum of the positive
differences. Factoring out a common marginal expresses joint distance as the average
conditional distance.

A uniform matrix \(U\) into \(\mathbb{Z}_q^d\) maps \(r\)
fair bits to a distribution whose expected fixed-key distance from uniform is at most
\begin{equation}\label{eq:hash}
  \tfrac12\sqrt{2^{L-r}}.
\end{equation}
Distinct inputs differ by a unit at some coordinate. Exposing that column last gives
collision probability \(2^{-L}\). Expanding the collision probability of two independent
inputs shows that the expected sum of squared deviations from \(2^{-L}\) is at most
\(2^{-r}\). Two applications of Cauchy--Schwarz, first to the sum of absolute deviations
and then to the expectation, give the bound. Translations preserve the distance, and mixtures cost at most
the same bound. For independent fresh inputs at a fixed key the successive costs add, also
with adaptive translations as in Section~\ref{sec:result}.

\paragraph{Bounded sampling and raw bits.}
Honest randomness consists of independent fair bits. The simulator samples an integer below
\(D>1\) by trying \(\lceil\log_2D\rceil\) bits up to \(64\rho\) times, accepting below
\(D\) and taking index zero on exhaustion. For \(D=1\) the result is zero. The charge per draw is
at most \(2^{-64\rho}\). Rational choices use integer counts, skipping zero-mass
entries. A fair-bit block of prescribed weight is obtained by unranking a uniform index
below the binomial count. The first subinterval counts continuations starting with zero
at unchanged weight. In the other subinterval the sampler subtracts that count, emits
one and decreases the weight. This partition proves uniformity by induction. All counts can be computed
by integer products and exact division or addition recurrences. The caps make every
algorithm strict polynomial time. Coins used just for conditional sampling belong to the
simulator.

\section{Short openings with a shared conditional distribution}\label{sec:sampler}

The gadget trapdoor has the form developed by Micciancio and
Peikert~\cite{MP}. We need more than a preimage for a single public column:
every disclosed difference involving its seed constrains the same preimage.
The sampler below incorporates the likelihoods of all those masks. We prove
its conditional law directly rather than assuming a preimage-sampling oracle.

An explaining matrix and trapdoor in either dimension are
\begin{equation}\label{eq:trapdoor}
  D=[U\mid G-UR],\quad U\gets\mathbb{Z}_q^{d\times m},\quad
  R\gets\{0,1\}^{m\times L}.
\end{equation}
Arrows to sets denote independent uniform draws. By \eqref{eq:hash} its public distance
from uniform is at most \(L2^{(L-m)/2}/2\). A short seed \(r=(x,z)\) is uniform on
\[
  [0,B-1]^m\times\{0,1\}^L
\]
where intervals of seeds mean integers. The seed coordinates use raw fixed-width bits
since \(B\) is a power of two. At a genuine \(D\) of width \(M\), any short opening of
\(E_D(b;r)=Dr+bv\) has residual within \(M\eta B<q/4\) of \(bq/2\). Thus the bit is
unique.

A wide mask coordinate is sampled as \(\chi_{F^2}\), replacing \(|u_i|>H\) by zero and
retaining the original bits. For analysis first use the law conditioned on \(|u_i|\le H\),
including the uniformly ranked raw tape within each weight. The distance is at most
\(2e^{-16\rho}\le\delta\) per coordinate, since conditioning a law away from an event
costs its probability. Also \(\Pr(|u_i|>H/2)\le2e^{-4\rho}\) before conditioning and at
most \(2e^{-4\rho}/(1-2e^{-16\rho})\le\delta\) after conditioning. The common factors of
the conditioned probabilities will cancel.

For \(0\le l\le3L\) displayed shifts \(s_j\in\mathbb{Z}^M\) with \(\|s_j\|_\infty\le
H/2+B\), define
\begin{equation}\label{eq:weights}
  w_i(a)=\prod_{j=1}^l \binom{2F^2}{F^2+a-(s_j)_i},\qquad
  w(r)=\prod_{i=1}^M w_i(r_i).
\end{equation}
All arguments \(a-(s_j)_i\) for \(a\in[-L,B-1]\) are inside \([-H,H]\) since \(L\le B\)
and \(4B\le H\). These weights implement the likelihood of masks \(u_j=r-s_j\). With the
uniform short prior, the tilted seed has probability proportional to \(w(r)\) on the short
box. For \(a,a'\in[-L,B-1]\),
\begin{equation}\label{eq:slope}
  \left|\log\frac{w_i(a)}{w_i(a')}\right|
  \le 3N\,\frac{4H}{F^2}|a-a'|\le 2^{-26}\frac{|a-a'|}{B}.
\end{equation}
Here \(H\le F^2/2\) and \(12NH/F^2=48N f/F\). The empty product is one.

\paragraph{Flatness for all allowed shifts.}
Except with probability \(2^{-80L}\) over \(U\), for every \(R,l,s_j,y\) as above the
normalized tilted seed satisfies
\begin{equation}\label{eq:flat}
  \Pr[Dr=y]\ \in\ (1\pm2^{-10L})\,2^{-L}.
\end{equation}
To see this, pin any subset of at most \(4L\) of \(m\) input bits to zero. There are at
most \(64^{4L}(1+1/64)^{256L}\le(64e)^{4L}<2^{32L}\) subsets by expanding the power. The
expected distance of the remaining hash from uniform is at most \(2^{-251L/2}\) by
\eqref{eq:hash}. Markov's inequality and a union bound put every distance below
\(2^{-12L}\) except with probability at most \(2^{32L+12L-251L/2}\le2^{-80L}\). At a good
\(U\) the relative error at every point is at most \(2^{-11L}\), including arbitrary
translations.

The tilted coordinates are independent. By \eqref{eq:slope} each tilted \(x_i\) contains a
mixture component of weight \(1-2^{-20}\) that is uniform on \([0,B-1]\), because the
minimum to maximum ratio exceeds this weight. With independent component choices,
the chance that \(4L\) or more coordinates come from the remainder is at most
\(2^{32L-80L}=2^{-48L}\). Otherwise we fix all remainders, all \(z\), and all but the low bit of each uniform coordinate. The
remaining free bits use the preceding good-key estimate. The exceptional mixture mass
contributes at most \(2^L2^{-48L}\) to relative error. This proves \eqref{eq:flat}
simultaneously, even if the shifts were chosen using the public matrix.

\paragraph{Inversion with the trapdoor.}
Proposing a seed uniformly would leave the full product of mask likelihoods
in the acceptance test. Instead we sample with those likelihoods on a
slightly enlarged box. Only their change under a shift by \(Rz\), and the
weights of the binary coordinates, then enter the acceptance probability.

For the tilted law conditional on \(Dr=y\), the proposal has independent coordinates
\[
  a_i\in[-L,B-1]\ \text{with weights } w_i(a_i)\quad (1\le i\le m),
  \qquad z=[y-Ua],\quad x=a+Rz .
\]
The sampler rejects \(x\) outside the short box and otherwise accepts with probability
\begin{equation}\label{eq:accept}
  \frac14\prod_{i=1}^m\frac{w_i(x_i)}{w_i(a_i)}
  \prod_{i=1}^L\frac{w_{m+i}(z_i)}{w_{m+i}(0)}.
\end{equation}
This construction applies to \emph{every} \(U,R,y\). In fact \(Dr=Ua+Gz=y\), and a valid
preimage has the unique proposal \(a=x-Rz\) in the enlarged box. Thus after cancellation
the accepted mass is exactly proportional to \(w(r)\). By \eqref{eq:slope} the absolute
log of the product is at most \(2^{-26}(mL+L)/B<1/4\), so the probability is in
\([1/8,1/2]\). A proposal in \([0,B-1-L]^m\) always gives a valid \(x\). The probability
of missing that interior is at most \(4mL/B\le1/64\), using at most \(2L\) excluded values
per coordinate and a weight ratio below two by \eqref{eq:slope}. The per-trial success
probability exceeds \(1/16\).

If all \(64\rho\) trials fail, the sampler falls back to \(a=0,z=[y],x=Rz\). This is a supported preimage
because \(L<B\). With exact integer draws the accepted proposals have the same normalized
law on every trial, so the cost versus that law is at most \((15/16)^{64\rho}\le\delta\)
before adding integer draw charges. Each proposal requires polynomially many integer
weights, each a product of at most \(3L\) counts with at most \(2F^2+1\) bits each.
Equation \eqref{eq:accept} also uses only polynomial bit length. In particular with no
shifts one can give a uniform column first, then open it to either bit using
\(y=\mathrm{column}-bv\). At a good key \eqref{eq:flat} and \eqref{eq:accept} give the
honest joint law up to the displayed errors. The preimage equation holds even on fallback.

\section{A local proof for circuits}\label{sec:local}

The same wire value can enter several checks. On corruption the prover must
explain all their responses with one seed for that wire. We separate the
key that permits this explanation from the key that forces a consistent
assignment in every accepting proof.

\subsection{Proof algorithm}

We represent the circuit by predicates on at most three bits, including unary public-value
and output checks. Each incidence of a wire has its own copy, with equality predicates
joining consecutive copies. A tautological unary predicate covers each unused input.
Each copy belongs to at most three predicate positions. A satisfying assignment
yields a consistent evaluation by equality and induction on the circuit. Every satisfying
evaluation extends by copying.

Here \(d=n+1\). The explaining key contains \eqref{eq:trapdoor} and \(D_s\) independent
uniform \(d\)-by-\(L\) matrices \(B_i\). The extracting key has a genuine \(D\) with
secret \(s\) and
\begin{equation}\label{eq:extract-key}
  B_i=U_i+[s]_i G,
\end{equation}
where the bits are the \(nk\) bits of the secret, and all \(U_i\) are genuine under
\emph{one} other independent secret \(s'\). When only the public key of this component
is used, we can compare the two key distributions in either direction. In the forward
direction we replace \eqref{eq:trapdoor} by uniform statistically, change \(D\) to genuine
in one decision, then change all \(B_i\) to \eqref{eq:extract-key} in one decision with
locally generated \(s\). The first decision needs no knowledge of \(s\) because the
\(B_i\) are still uniform. The reverse comparison retraces these changes.

For each wire copy of value \(b\), the prover sends \(U_b=E_D(b;r)\) with an independent short seed.
Each predicate \(P_0\) has \(L\) repetitions. In each repetition every position gets a
mask column \(F_0=E_D(m_0;u_0)\), using a fair mask bit and \(M\) fresh wide coordinates
as in Section~\ref{sec:sampler}. The prover also sends a table with one independent short commitment
per tuple \(j\) to the bit \(P_0(j\oplus m_0)\), using vector notation for masks. The
challenges are a deterministic function of the first messages below.

\begin{itemize}
\item For zero, reveal mask bits and wide integer vectors and open the whole table to its
  shifted predicate.
\item For one, for each position open \(U_b-F_0\) to \(a_0=b\oplus m_0\) with signed
  integers \(s_0=r-u_0\). Open the table cell at the tuple \(a_0\) to one.
\end{itemize}

The verifier checks the equations, bits, widths, prescribed cells and values. The mask bound is \(H\),
the difference bound is \(H+B\) and table seeds must be short. Both response layouts have
zero in unused slots and follow predicate, repetition, position and lexicographic cell
order. A true evaluation passes for all challenges, since \(2v=0\) and the selected cell
has value one. The prover retains every seed and raw bit, even for unopened cells.

\subsection{Generating the challenge and proving soundness}

The challenge plays the role of a correlation-intractable challenge in
Plain-LWE NIZK~\cite{PS,CSW22}. We need a particular property: for each
predicate the challenge must disagree somewhere with a privately computed
prediction. We prove it by evaluating a bounded-width program, without
assuming a general correlation-intractability theorem.

Let \(E_0=M\eta H\). At an extracting key call \(t_s^T c\) the residual of column \(c\).
The prediction is zero exactly when each mask residual in the repetition is within \(E_0\) of a bit
center and the nearest-bit decodings of the table equal the predicate shifted by the
decoded mask bits. Otherwise it is one.

An accepted zero response necessarily agrees with the prediction. The informative case
is an accepted one when the prediction was zero: each global column then decodes to
the XOR of its opened difference bit and decoded mask
bit. Indeed the difference residual error is at most \(M\eta(H+B)\le 2E_0\), so the total
error is at most \(3E_0<q/4\) by \eqref{eq:margins}. The selected table cell really
decodes to one by its short opening. Thus the predicate holds on those global decodings
even if the remaining commitments were malformed.

The prediction is a deterministic layered branching program on bits of \(s\). For each
column the accumulator starts at its last entry. On reading bit \(i\) of secret coordinate
\(j\), it subtracts \(2^i\) times column coordinate \(j\) modulo \(q\) if the bit is one. This computes
the exact residual. The table scan retains the three mask bits and a failure bit.
At most \(11D_s\) reads and width \(32q\) suffice. Public data and flag updates can be
folded into transitions or the terminal labeling. The same program is defined at every
public key without knowing \(s\).

In repetition \(r_0\in\{1,\ldots,L\}\) a terminal predicting \(c\) receives the vector
\(cG_{r_0}\) from the corresponding column of \(G\). Public evaluation visits each node
once, in reverse topological order. A node that reads secret bit \(i\) combines its
successor vectors \(z_0,z_1\) as follows:
\begin{equation}\label{eq:evaluate}
  z=z_0+B_i[z_1-z_0].
\end{equation}
For this predicate, \(Z\) denotes the sum of its \(L\) root vectors. Its challenge string is
\([Z+v]\). For \eqref{eq:extract-key}, projection by \(t_{s'}^T\) follows the actual
secret child at each step plus an error of norm at most \(L\eta\) from \(U_i\) times
binary digits. Only the chosen path contributes. If the challenge string agreed everywhere
with the prediction vector \(p\), we would have \(Z-Gp=-v\), whose projected norm is
\(q/2\). The sum of the path bounds is at most \(11D_sL^2\eta<q/2\) by \eqref{eq:margins}.
There must be a disagreement per predicate. In an accepting proof it has challenge one and
prediction zero. The same global decodings therefore satisfy every predicate. Their
private input positions give extraction with no error or dependence of the margin on
circuit size.

\subsection{Explanation algorithm}

The explaining key lets the simulator start with the all-zero assignment even if it
does not satisfy the circuit. It generates global columns and masks as usual except
that a wide coordinate exceeding \(H/2\) in absolute value becomes zero with a canonical
weight-\(F^2\) tape. Every table column is independently uniform before the actual
challenges are computed. The simulator gives the usual provisional mask and difference
answers and obtains each required table opening from \eqref{eq:accept} with no shifts,
forcing the cell selected by a one response to one. It retains the public transcript,
opened cell seeds and zero-response mask tapes. All shown differences are bounded by
\(H/2+B\).

Once a satisfying assignment is known, the zero responses stay fixed. For each global
copy the one responses specify shifts \(s_j\), at most \(3L\) in all. The simulator draws
one short \(r\) by \eqref{eq:weights}--\eqref{eq:accept} at target \(U_b-bv\), where
\(U_b\) denotes the fixed global column and \(b\) the new bit. Each one mask must now be
\(a_0\oplus b\), with seed \(r-s_j\). This reproduces the mask column by the verified
difference equation and is within the mask bound by Section~\ref{sec:sampler}. The simulator
unranks raw mask blocks conditional on these weights and fills the unopened cells with
\eqref{eq:accept} at the required bits. Satisfaction guarantees the values of the selected
cells in one responses; zero tables are unchanged.

Even on fallback, replay on the disclosed assignment reproduces every public byte
and gives consistent intermediate computations.

\subsection{Distribution including raw tapes}

It remains to compare the probabilities of the disclosed tapes. Under the conditioned
wide law of Section~\ref{sec:sampler}, we first replace the table commitments of a
satisfying execution by uniform columns with exact conditional short
seeds given the required bits. At a good key this costs at most \(2^{-10L}\) per cell by
\eqref{eq:flat}, \emph{before} computing challenges. For any assignment define a
provisional transcript law using uniform tables and conditional openings, always forcing
the chosen one cell to one. This agrees with the replaced transcript law for a satisfying
assignment. The provisional generator implements the zero assignment up to mask tails and
sampler caps.

Fix a transcript with shifts of norm at most \(H/2+B\). The challenges are fixed. Every
zero answer fixes its masks. At a one answer the mask bit is forced with probability
\(1/2\) for either candidate bit and its seed must be \(r-s_j\). Its column equation then
follows from the difference and global equations. Opened table kernels are fixed by the
transcript, including the forced one values. Summing out hidden tapes, the only
assignment-dependent mass factors are, one per copy,
\begin{equation}\label{eq:posterior}
  \sum_{Dr=U_b-bv,\ r\ \mathrm{short}} w(r).
\end{equation}
Equation~\eqref{eq:posterior} is a scalar normalizer: on transcripts of
positive mass the conditional kernel assigns each seed in this sum its
weight \(w(r)\) divided by the sum, and zero elsewhere.
The normalizer \(\sum_{r\ \mathrm{short}}w(r)\) is bit-independent. By \eqref{eq:flat} the
factor ratio in either direction is at most \((1+2^{-10L})/(1-2^{-10L})\). As we change one copy
at a time in the provisional laws, the bounded-transcript positive difference costs at
most \(4\cdot2^{-10L}\) per change. In each law an out-of-range shift requires a wide
coordinate beyond \(H/2\), charged by the unconditional sum of coordinate tails since all
masks precede the challenge. This avoids conditioning on any particular challenge
probability.

Given a bounded transcript in the replaced satisfying law the hidden global seeds have
independent conditional kernels normalized by \eqref{eq:posterior}. The conditional wide tapes are
uniform among strings with the specified weights. Unopened table seeds are conditionally
independent given the masks. Opened short seeds are their own raw bits, and zero-response
tapes have the same conditional weight law, up to the stated clipping charge. Thus the
explanation algorithm implements exactly the needed conditional distributions up to the
sampler and tail errors. Formally one may keep zero mask tapes in the transcript
comparison before summing, as their probabilities do not depend on the assignment. On bad
shifts charge the entire exceptional mass. This proves simulation with delayed tapes even
conditional on a good explaining key and its trapdoor. Comparing two satisfying
assignments through the common provisional transcript without their private tapes also
proves statistical witness indistinguishability \emph{at these keys}.

\section{Hashes, private collision tests and signing}\label{sec:signatures}

The simulator will sign digests privately. If an adversary obtains authorization
for a new digest, we need to recognize the first such event without giving the
adversary a test for it. The distinction between public hashing and a private
collision test will matter here.

\subsection{Hashes and private collision check}

A basic hash \(\mathsf{H}\) is a uniform \(n\rho\)-by-\(8h\) matrix modulo \(q\) on binary
inputs, with output the \(h\) canonical bits. For a tuple encoded by \(a\) we extend
\(a1\,0^{|a|}\) with leading zeros just to the next block boundary, if needed. Blocks
have length \(h\). From initial state \(0^h\), a block \(b\) updates the state by hashing
\(0^{6h}\Vert\mathrm{state}\Vert
b\). We denote the result by \(\mathsf{H}^*\).
No stream can be a proper suffix of another: counting zeros from the right recovers
the tuple encoding length and thus the number of blocks. For two distinct
tuples with equal digest, tracing equal basic inputs backwards from the end must
therefore reveal a basic collision: otherwise the streams would coincide.

For a second hash take \(D_J\) as in \eqref{eq:trapdoor} at height \(n\rho\) and an
independent uniform matrix \(N_J\) of that height and width \(h\). The salted hash is
\begin{equation}\label{eq:salt}
  J(a;r)=[N_Ja+D_Jr],\qquad a\in\{0,1\}^h.
\end{equation}
A salt \(r\) is a short seed of the hash dimensions. Given a prescribed digest one can
open to any \(a\) by \eqref{eq:accept} with no shifts, subtracting \(N_Ja\). If at the
comparison \(a\) is chosen independently of the fresh digest given the key and previous
data, the uniform digest and conditional salt can be exchanged for an ordinary salt and
computed digest by \eqref{eq:flat}--\eqref{eq:accept}. We will arrange this independence
at each exchange. The outer pair \((\mathsf{H},J)\) is separate from the independent basic
\(\mathsf{H}_s\) for signing.

\paragraph{A private test for one collision.}
The following private test applies to a single selected collision at uniform matrices,
including \([N_J\mid D_J]\) after removing the public trapdoor distribution. The reduction
builds each matrix by stacking \(\rho\) independent blocks of \(n\) rows from the top coordinates of
disjoint LWE challenge columns. It withholds \emph{all} responses. The public data have
exactly the desired uniform law in both challenge cases. A collision gives a nonzero
integer difference \(z\) of length at most \(258h\le 2^9N\) and coordinates of absolute
value at most \(B\). For \eqref{eq:salt} use the difference of concatenated inputs
including salts. In each block check
\begin{equation}\label{eq:mark}
  |z^T\mathrm{responses}|_q\le T_c.
\end{equation}
On LWE all checks pass except possibly when some error exceeds \(\eta\), charged per
challenge column. Indeed the matrix times the difference vanishes in every block. The same
secret works throughout. In the uniform case, conditional on the public computation and
selection, each nonzero \(z_i\) gives a uniform translate of a subgroup of spacing
\(g=\gcd(z_i,q)\le B\) after fixing the other responses. An arc of length \(2T_c\)
contains at most \(1+2T_c/g\) grid points. Independent responses across blocks give pass
probability at most \(((2T_c+B)/q)^\rho\le\delta\). Even a quantum computation selecting
the classical collision has no access to the private responses. The test only changes the
reduction's final bit.

\paragraph{Guessing through a short label.}
An opening that agrees exactly with an unused secret need not yield a collision.
Suppose a private classical value has maximum atom
\(\mu\), independent of the other initial data given the preceding history. Until a
stopping condition its only influence on the computation is via one of \(D_0\) possible
labels. The probability of a correct guess made before that condition is at most \(\mu
D_0\). For each label the quantum computation induces a subprobability distribution on
guesses before the stop. Weighting its entries by the input probabilities and summing
over values with that label gives at most \(\mu\). This allows adaptive decisions to quit,
publish an opening, or expose a party. In particular no argument fixing quantum coins is
required.

\subsection{Signing a digest}

The signing key is for fixed-length \(h\)-bit digests. Its public part consists of \(\mathsf{H}_s\), a uniform
\(h\)-bit root \(R_s\), \(u_s=\mathsf{H}_s(X_s)\) for uniform \(X_s\in\{0,1\}^{8h}\), and
an independent explaining public key from Section~\ref{sec:local}. The signer retains \(X_s\). For
\(d_0\) it forms a fresh bank \(V=(\mathsf{H}_s(X_{i,b}))_{1\le i\le h,\ b=0,1}\) from
independent uniform \(8h\)-bit values and gives the Section~\ref{sec:local} proof \(\pi_s\) of
\begin{equation}\label{eq:signature}
  \mathsf{H}_s(X)=u_s\quad\lor\quad
  \text{there is a path from the leaf for }\mathsf{H}_s^*(V)
  \text{ to }R_s .
\end{equation}
The bank digest is a public input recomputed by the verifier. For a path, hash the leaf
\(00\Vert\mathsf{H}_s^*(V)\Vert0^h\Vert r\), then \(\rho\) parent inputs
\(01\Vert\mathrm{left}\Vert\mathrm{right}\Vert r\). Each \(r\) has \(6h-2\) bits, and each
parent has a sibling and an orientation bit as witness. The last output must be \(R_s\).
Honest generation uses the first branch with fixed padding and zeroes the unused witness
fields. The signature contains the bank, \(\pi_s\), and the \(h\) openings indexed by
\(\mathsf{H}_s^*(d_0,\pi_s)\), one per bit. Verification checks the proof, syntax and hashes
of the selected openings. This is perfectly correct.

The full verifier on this fixed-length input has a uniform polynomial-size fan-in-two
Boolean circuit. In particular Section~\ref{sec:local} has at most \(11D_s\) layers of
\(32q\) states per repetition and uses polynomial word operations per state. One can
enumerate all states, selecting successors by equality tests against every possible index
and OR of the selected bits. All lengths are fixed by \eqref{eq:scales},
\eqref{eq:signature}, the circuit construction and the specified proof format. The
time-unrolling construction of Section~\ref{sec:result} suffices, taking verification key
bits as additional public inputs. We fix one such padded circuit and its gate order
throughout. The verifier of \eqref{eq:signature} contains only the local proof, without
the outer proof of Section~\ref{sec:proof}. There is no recursive size equation.

\subsection{A new signed digest}

Consider a computation that uses signing privately, possibly releasing functions of
signatures, and can recognize a valid signature on a digest never signed so far. The proof
below applies at the \emph{first} such designated event before any other active stop. No
rule prior to selection may use the signing secret or unused bank openings except through
their public hashes and the prescribed signature generation.

\begin{enumerate}
\item For a polynomial bound \(Q\) on signatures presample \(Q\) independent banks. If
  \(Q>2^\rho\) use the trivial bound in Section~\ref{sec:loss}. Otherwise place them left
  to right at the first \(Q\) leaves of a depth-\(\rho\) tree. Hash occupied leaves and
  ancestors as in \eqref{eq:signature}. A maximal empty subtree is represented by the
  single hash of \(10\Vert0^{2h}\Vert r\). All salts are fresh uniform. Only
  \(2+2Q(\rho+1)\) nodes or fewer need materialization. Replace the uniform root by the
  computed root. By \eqref{eq:hash} on the last \(6h-2\) columns, its expected distance is
  at most \(\frac12 2^{(h-(6h-2))/2}\le\delta\). At a fixed matrix and fixed data below
  the root the other terms are a translation. The private root salt has no other use yet.
\item Prove \eqref{eq:signature} using the corresponding path instead of \(X_s\). The
  witness comparison of Section~\ref{sec:local} applies with fresh coins for each
  signature, even to subsequent processing of its full public bits. Neither proof tape is
  exposed. With these path proofs, change the signing local key to extracting in two
  decisions. The driver needs no signing proof trapdoor during these changes. Recognition
  still uses public verification.
\item At the resulting distribution, if the proposed bank equals an issued bank, take its
  first issuance. The two signed digests differ. Equal certification digests yield a
  collision in \(\mathsf{H}_s^*\). Otherwise the first differing selection bit requires an
  opening unused at that issuance. Compare with the stored opening. A difference yields a
  basic collision and equality is a guess.
\item For any other bank, extract from \eqref{eq:signature} using the local key, now
  generated locally for the collision test. A witness for the first branch either collides
  with \(X_s\) or guesses it exactly. For a path compare at the root and follow the proposed
  orientation down the stored tree. Distinct hash inputs at equal output give a collision,
  including any encounter with an empty node because its domain bits differ. Equal inputs
  force equality of the relevant child outputs, and ultimately of the leaf digests. A
  different bank at that leaf yields a collision in \(\mathsf{H}_s^*\). Otherwise the leaf
  is an unissued presampled bank and even the first requested opening is unused. Compare
  that opening as in step 3.
\end{enumerate}

For each secret the guessing experiment ends at its first use beyond the public label,
for instance at publication of that opening. The signed subset is determined from hashes and independent
proof data before publication. In the final game \(X_s\) is used only via \(u_s\), and all
presampled tree data use only the bank hashes. The guessing bound gives \((1+2hQ)2^{-7h}\)
in total. The first occurrence convention also handles equal public banks arising from
independent draws. Selection of the position precedes the comparison to its unused value.
At most one collision is needed for \eqref{eq:mark}. Section~\ref{sec:comparisons} uses
these changes in both directions with signed probabilities, without budgeting a decision
switch per signature.

\section{Gate-local authorization on shared encrypted wires}\label{sec:authorization}

We need to distinguish a valid signature from an inconsistent evaluation
without accumulating error over the whole verifier. Here \(K\) denotes an
encryption key, not the numerical loss in the security bound.

The independent genuine matrices \(K,K_w,A\) have width \(m\) and height \(n+1\). For
\(K\) or \(K_w\) the bit encryption is
\[
  \operatorname{Enc}_K(b)=Ka+bv,\qquad
  a\gets\{0,1\}^m .
\]
Each column uses fresh bits. By \eqref{eq:margins} the secret row recovers every
honestly encrypted bit. At a uniform key each column can be replaced by uniform at
expected fixed-key cost \eqref{eq:hash}, even for a bit selected using the key. The
encryption seed is private in this comparison.

\subsection{Shared wires and local tests}
For the verifier circuit of Section~\ref{sec:signatures}, take one arbitrary column in an
array \(C\) per signature input bit and per internal wire, including the output. Every use
of a wire refers to the same position. Key and digest inputs are public. The tests \(t\)
are local:

\begin{itemize}
\item For each gate, decrypt its referenced columns by nearest-bit decoding with \(K\)'s
  row, substitute public operands directly, and check its truth table including the gate
  output.
\item Check constant wires as appropriate and test that the output is one.
\end{itemize}

Write \(P_t(C,d_0)\) for the bit returned by test \(t\), and \(P_{\mathrm{all}}=\bigwedge_t
P_t\). Each test looks at at most three columns. The list is nonempty and depends in size
only on \(n\). On \emph{arbitrary} \(C\), if all tests pass, decoding the signature input
positions supplies a verifying signature on \(d_0\). This follows by induction on gates,
since repeated reads give the same deterministic bits. Conversely encrypting an actual
valid signature and its evaluation makes every test one.

\subsection{Public evaluation and correction}
One encrypted conjunction would put the verifier's size back into the
correction. Instead each test gets its own public vector and, in
Section~\ref{sec:parity}, its own row encrypting the whole witness.
Sharing the wire array is essential: independently chosen columns at
different occurrences of one wire would not imply a consistent evaluation.
The extractor scans all rows without guessing the failed gate. This costs
a test-by-witness array and the full verifier circuit; their size does not
enter the decoding margin.

Let \(x_i\) be the \(D_s\) bits of the secret of \(K\). Publish
\begin{equation}\label{eq:trace}
  B_i^*=A R_i+x_i G,\qquad
  R_i\gets\{0,1\}^{m\times L}.
\end{equation}
Each test has a separate exact accumulator scan as in Section~\ref{sec:local}, saving
at most three bits, with at most \(3D_s\) reads and width at most \(32q\). The recurrence
\eqref{eq:evaluate} with matrices \eqref{eq:trace} and terminal vectors \(0,v\) gives
the public root \(X_t\). There is \emph{no} evaluation of a conjunction on the encrypted
bits by \eqref{eq:evaluate}. For every input,
\begin{equation}\label{eq:correction}
  X_t=A r_t^*+P_t(C,d_0)v\pmod q,\qquad
  0\le (r_t^*)_j\le3D_s L\le C_{\max}.
\end{equation}
Indeed the substitution in \eqref{eq:evaluate} gives the selected child plus \(A
R_i[z_1-z_0]\) exactly modulo \(q\). Sum those nonnegative integer corrections on the
actual path. The simulator knows the secret and all \(R_i\) and computes them directly.
The number of other tests and the application size are absent from \eqref{eq:correction}.

In a game using neither the secret of \(A\) nor the corrections, a decision switch can
make \(A\) uniform using locally known \(x\) and independent \(R_i\). Then replace all
\(B_i^*\) by independent uniform matrices at cost at most \(D_s L\,2^{(L-m)/2}/2\) by
\eqref{eq:hash}. In this last distribution the public data no longer need \(x\) for
\eqref{eq:trace}. To switch \(K\) itself, all private tests using \(x\) must also have
ended.

\section{A delayed encryption for each test}\label{sec:parity}

The same row must admit a delayed explanation when its test passes and
allow decryption when it fails. For every test \(t\) and every private witness
position with bit value \(b\), the prover independently samples \(\rho\) blocks.
In \eqref{eq:cipher} the second subscript
denotes the value, not the position; equal bits at distinct positions still
use separate columns and fresh blocks. In a
block take \(r^{(j)}\) uniform in \([0,W-1]^m\) and \(z^{(j)}\) a fair bit. These are raw
fixed-width bits. Let \(r,z\) be their respective integer sums. Transmit
\begin{equation}\label{eq:cipher}
  D_{t,b}=A r+X_t z+bv .
\end{equation}
The opening relation checks \(0\le r_i\le\rho(W-1)\), \(0\le z\le\rho\), the bit, and
\eqref{eq:cipher}. Every integer in either range can be written as such a sum by
successively taking up to the per-block maximum. At a test with \(P_t=0\), every supported
opening decodes under \(A\) to \(b\) by \eqref{eq:correction} and the third bound of
\eqref{eq:margins}. A single such test recovers a complete witness if all its bits satisfy
these equations for the same witness.

\subsection{Parity at an authorized test}
Here the conditional sampling problem is different from that of
Section~\ref{sec:sampler}. A single box can have boundary points where only
one parity is possible. We first bound the absolute signed mass of these
and all other points together, then use independent blocks to reduce the
bound. We repair any remaining one-parity point before transmitting.

Now fix a test with \(P_t=1\), the prefix, all keys and \(\alpha=r_t^*\). Write
\(a=r+\alpha z\) over the integers. The column equals
\(Aa+((z\bmod 2)\oplus b)v\).
For a single block let \(\nu(a)\) be the joint mass at \(a\) with even parity minus that
with odd parity. It is half the difference of the uniform box law and its translate by
\(\alpha\). Their overlap has relative volume \(\prod_i(1-\alpha_i/W)\), whence
\begin{equation}\label{eq:overlap}
  \sum_a|\nu(a)|=1-\prod_i(1-\alpha_i/W)
  \le m C_{\max}/W\le 1/64.
\end{equation}
When adding independent blocks the signs of the parity multiply. Thus the signed mass of
the sum is the \(\rho\)-fold convolution. Its absolute sum is at most \(2^{-6\rho}\) by
\(\sum_y|\sum_a f_1(a)f_2(y-a)|\le\sum_a |f_1(a)|\sum_y |f_2(y-a)|\).
Replacing parity by a fair independent bit costs half that bound. The marginal mass of
\(a\)'s with just one feasible parity is at most \(2^{-6\rho}\), since their entire mass
enters the absolute sum.

\subsection{Generating and reconstructing the blocks}
At creation the simulator draws temporary ordinary blocks to obtain \(a\). It enumerates
\(0\le z\le\rho\), testing whether \(r=a-\alpha z\) lies in the allowed range. If either parity
is missing it replaces \(a\) by \(\alpha\), where \(z=0,1\) work. It sends~\(Aa+\xi v\) for a fresh fair bit \(\xi\).

Once \(b\) is known, the number of compatible tapes determines the sampling law,
up to integer sampling caps. The counts start at \(c_0(0)=1\) and zero elsewhere, with
\[
  c_j(t)=\sum_{i=0}^{W-1} c_{j-1}(t-i).
\]
The simulator draws \(z\) of parity \(\xi\oplus b\) with weights
\begin{equation}\label{eq:counts}
  \binom{\rho}{z}\prod_{i=1}^{m}
  c_\rho(a_i-\alpha_i z).
\end{equation}
This fixes \(r=a-\alpha z\). The simulator unranks the bit string of weight \(z\) and, for
each coordinate, a string of \(\rho\) box entries of sum \(r_i\) by the recurrence, using
consecutive subintervals of the indicated counts. It returns the entries as raw bits
in block order. The counts enumerate all compatible tapes once. There is positive mass for
the requested parity. The recurrence takes polynomial time over \(0\le t\le\rho(W-1)\)
with counts at most \(W^\rho\).

Conditional on either feasible \((a,z\bmod2)\) these are exactly the honest tape kernels.
Comparing the joint law of \(a\) and parity first, then applying those same kernels
(extended arbitrarily on impossible pairs), proves closeness including tapes, at most
\(2\delta\) per column plus the integer draw charges. No uniformity of \(A\) is used. Even
on fallback this gives an exact replay. The temporary blocks and \(\xi\) are simulator
data only.

\section{Public proofs and the two extraction routes}\label{sec:proof}

The simulator must remember how to explain each proof. In contrast, the
extractor needs just two decryption rows, the same for every proof under
the reference string. We describe where these rows enter the construction.

\subsection{One setup}

The public string has three parts, with independent coins except for the
dependencies specified here.

\begin{enumerate}
\item Both setups include \((\mathsf{H},J)\), the public signing key of Section~\ref{sec:signatures},
  \(K,K_w,A\) and \eqref{eq:trace}. In both, \(D_J\) is as in \eqref{eq:trapdoor}
  and the signing local key is explaining.
\item The outer circuit has a separate \emph{extracting} local proof key of Section~\ref{sec:local}
  in the real setup and an explaining key in the simulated setup.
\item For commitments use a separate genuine \(D_{\mathrm{com}}\) of height \(n+1\) and
  width \(M\), with \(Y_*=D_{\mathrm{com}}r_0\) for a fresh short seed. In the simulated
  setup use \eqref{eq:trapdoor} and \(Y_*=D_{\mathrm{com}}r_1+v\) on a fresh short seed.
\end{enumerate}

The simulator keeps the explaining trapdoors, \(r_1\), the signing secret, the secret of
\(K\), the \(R_i\) of \eqref{eq:trace}, and the decryption rows of \(A,K_w\). Only the
last two rows are needed for stateless extraction. The local setup resource supplies only
the public string to honest parties. They have no setup coins to erase.

\subsection{Ordinary proof}

Let \(R_Y\) denote the NP relation, with \(\ell_w\) private bits. Each randomized
operation uses fresh independent coins.

\begin{enumerate}
\item Make a bank \(V_o\) of \(2h\) entries indexed by \((i,b)\), \(1\le i\le h\),
  \(b=0,1\). Its opening is \((c_{i,b},r_{i,b})\) where \(c_{i,b}\) is a list of
  \(\ell_w\) uniform columns of height \(n+1\) and \(r_{i,b}\) is a short salt at the hash
  dimensions. The entry is \(J(\mathsf{H}^*(\mathrm{key},c_{i,b});r_{i,b})\). Here and
  below type labels in tuple hashes are distinct constants.
\item Draw the array \(C\) of Section~\ref{sec:authorization} as \emph{raw uniform
  columns} and a fresh short salt \(\omega\). The prefix \(j=(Y,V_o,C,\omega)\) determines
\[
  d_0=J(\mathsf{H}^*(\mathrm{prefix},Y,V_o,C);\omega).
\]
Compute all \(X_t\) publicly by Section~\ref{sec:authorization}.
\item For every test \(t\) send a list of \eqref{eq:cipher} for the same witness \(w\),
  one column per private position, with fresh blocks throughout. Denote the entire array
  by \(D_w\). Using the outer key give the Section~\ref{sec:local} proof \(\pi\) of the
  following disjunction
\begin{equation}\label{eq:branches}
  \begin{aligned}
    \mathcal{W}:\quad & R_Y(w)=1\text{ and every entry of }D_w\text{ opens by \eqref{eq:cipher}}\\
                      & \text{to the corresponding bit of this same }w;\\[2pt]
    \text{or}\quad\mathcal{A}:\quad & Y_*=D_{\mathrm{com}}r_1+v\text{ for a short seed, and }C\\
                      & \text{encrypts a valid signature and evaluation on }d_0 .
  \end{aligned}
\end{equation}
More precisely the second branch checks signature bits, every gate and the accepting
output, and a binary encryption seed under the actual \(K\) for every column in the
prescribed order. The first checks all integer ranges from Section~\ref{sec:parity}. The
public circuit is prescribed by the verifier with the actual setup,
\(Y,D_w,C,d_0,(X_t)_t\). Instantiate both branches on fixed-width fields, with invalid
encodings making the corresponding branch false. Generate using the true witness and sums
for \(\mathcal{W}\), the private fields of the unused branch set to zero strings. Integer
arithmetic and bit operations are polynomial time, so Section~\ref{sec:result} gives this
circuit without using the local proof of \eqref{eq:branches} as a subroutine of itself.
\item The body \(L_o=(j,D_w,\pi)\) selects \(a_o=\mathsf{H}^*(\mathrm{body},L_o)\). Append
  the \(h\) bank openings at \((i,(a_o)_i)\) in order as the certificate. Transmit the
  fields of the body other than the supplied \(Y\), followed by the certificate. The
  digests and \(X_t\)'s are recomputed.
\end{enumerate}

The verifier enforces all syntax, both recomputations, the local proof, and the hashes and
exact domains of all selected openings. It does not need the decryption keys. The prover
retains all raw bits, including unused bank openings. Perfect completeness follows for
every tape. At the real key any accepting local proof gives a satisfying assignment by
Section~\ref{sec:local}, and the binding of \(Y_*\) rules out \(\mathcal{A}\). This proves
perfect soundness for every generated real key. Separately, whenever \(K\) is genuine,
truth of \(\mathcal{A}\) implies \(P_{\mathrm{all}}=1\) by perfect decryption, including
when \(D_{\mathrm{com}}\) is explaining.

\paragraph{Stateless extractor.}
For an accepted pair, the extractor decrypts each row of \(D_w\) with \(A\)'s row,
obtaining one candidate per test. It then decrypts each of the certificate's \(h\) lists
with \(K_w\)'s row. In fixed order it returns the first candidate satisfying \(R_Y\), or failure.
For length zero the only candidate is the empty string. No issue history, exposure status,
local proof trapdoor or predicate secret is an input.

\subsection{Generator and later exposure}

The generator needs a signature before it knows the prefix that determines the
signed digest. It samples the entries of \(V_o\) as independent uniform digests,
draws a uniform digest \(d_0\), signs it, evaluates the verifier and encrypts the
signature and actual evaluation under \(K\) to form \(C\). Inversion by \eqref{eq:accept}
at the hash dimensions gives a salt \(\omega\) opening that digest to the resulting
prefix hash. All tests now return one.

The generator computes all \(X_t,r_t^*\) by \eqref{eq:correction}, generates every
column of \(D_w\) by Section~\ref{sec:parity} before learning a witness bit, and runs
the provisional Section~\ref{sec:local} generator on \eqref{eq:branches}. This fixes
the body and selection digest. For each selected opening it draws an independent
uniform \(c\) and opens the fixed entry to its key hash by \eqref{eq:accept}. It saves
the handle for the proof.

On exposure with a valid \(w\), the simulator completes every copy of \eqref{eq:counts}
for its corresponding bit. Precisely these sums and \(w\) give the \(\mathcal{W}\)
assignment in \eqref{eq:branches}. The simulator explains the local proof for this
assignment with unused private inputs zero as in ordinary generation. For \emph{each
previously unselected} entry it forms a list of independent encryptions under \(K_w\)
of the bits of \(w\) and opens the fixed entry by \eqref{eq:accept}. It caches the entire state.
The raw bits for \(C\) and the lists are their canonical column bits, exactly the coins the ordinary
prover uses. The signature, its encryption randomness, temporary samples and
conditional-sampling coins are absent from ordinary generation. They are never claimed as
party coins. Re-executing the honest algorithm on the explained bits reconstructs every
retained intermediate value. This works even for a bad explaining key or sampling
exhaustion, by the supported fallback rules.

The generator uses the setup and independent fresh coins and requires no online signing
tree or traffic bound. An exposure handle is private per proof. Syntactically valid
instances can be simulated without any witness if no exposure is requested.

\section{Joint tape comparison on authorized prefixes}\label{sec:joint}

\paragraph{Why the comparison is computational.}
An authorized simulated prefix carries an encrypted valid signature and
trace. With the setup secrets, the tests of Section~\ref{sec:authorization}
recognize it. Here we keep authorization fixed while comparing tapes.
Only later, after the relevant stopping rules have been removed, can we
change the encrypted data. Similarly, an unselected bank opening can
carry a witness after exposure even though an opening selected before
disclosure contains raw uniform columns. Exact tape replay is compatible
with this distinction.

\paragraph{The intermediate experiment.}
In \(J_*\) the comparison machine has the true classical inputs under simulated setup.
It retains the uniform bank digests, signed prefix, conditional prefix salt and the
selected and unselected opening rules of Section~\ref{sec:proof}. The difference is that
it uses \emph{ordinary} \eqref{eq:cipher} and the ordinary proof of \(\mathcal{W}\) in
\eqref{eq:branches}, on the true witness. Commitment columns use the ordinary
input-dependent short seeds of Section~\ref{sec:uc}. The machine fills unselected bank
positions privately at issuance and retains an exposure flag.

Why can the comparison with \(J_*\) be statistical at this point? At an honest activation
we condition for analysis on the classical input and preceding private data. A delayed draw may be made
privately as soon as its conditioning data are available if the draw has no other effect
until read. This is just summing a probability kernel of total mass one over all
continuations before its first use. The simulator still makes the delayed draw only when
it learns the input. The history-block argument of Section~\ref{sec:result} permits this
change in the presence of arbitrary quantum memory.

\begin{itemize}
\item For a commitment, the comparison machine completes the bit openings on the true
  message. Section~\ref{sec:sampler} then lets us replace columns and seeds jointly by ordinary ones.
  These seeds fix the witness of the receipt proof and are used again at open and
  exposure.
\item Conditional on an authorized prefix, the comparison machine completes the
  Section~\ref{sec:parity} tapes on the true bits. For these fixed openings the satisfying assignment of \eqref{eq:branches}
  is known in the comparison, so Section~\ref{sec:local} changes the local transcript and
  all its tapes to ordinary generation. Now Section~\ref{sec:parity} changes the columns
  and their tapes to ordinary generation, with the local proof generated as common
  postprocessing. Equivalently, we can compare the joint distributions in generation
  order using the conditional kernels.
\item Selection and the selected openings are postprocessing of the body. The unused lists
  and salts can be filled early because until exposure no rule in Section~\ref{sec:uc}
  reads their private contents. After exposure they are the exact stored ones.
\end{itemize}

The public inputs of the local proof and these changes are valid for every supported
commitment and \eqref{eq:cipher} tape. In particular no authorization witness is used for
the honest \(\mathcal{W}\) proof. This comparison retains the hidden signed prefix
throughout. It removes the need to know \(r_t^*\) in later switches.

Only for the additional never-exposed requests of Section~\ref{sec:experiments} do we apply
Section~\ref{sec:parity} on a dummy all-zero witness-length string and \emph{keep} the
provisional proof of \eqref{eq:branches}. Its input is public, so it is common
postprocessing. These requests need no unselected opening, so their lists have independent
uniform columns and conditional salts from the outset. The signed prefix still
supplies an actual \(\mathcal{A}\) witness when needed in Section~\ref{sec:comparisons}.

\section{Protocol machines and straight-line UC simulator}\label{sec:uc}

For a receipt proof, the private witness includes the commitment seeds.
They may already be public by the time corruption calls for the proof tape.
The simulator therefore reconstructs the commitment before explaining the
proof, even if several other sessions have intervened.

\subsection{Real actions}

An honest sender checks the caller input, phase and relation. On a valid prove call it
enqueues the statement and Section~\ref{sec:proof} proof. To commit to \(b\), it forms
\(D_{\mathrm{com}}r_i+b_i v\) independently per bit using short seeds. It sends the vector
and its Section~\ref{sec:proof} proof that each ordered column has a short
opening to a bit. The private input encodes the bits and all integer and binary seed
coordinates with exact domain checks. The actual setup and public length enter \(Y\).
An opening consists of the instance, string and these same seeds. The sender retains
all inputs, raw coins, intermediate computations and packets.

A recipient checks the authenticated context, phase and proof. It records the first
acceptable initialization and outputs the corresponding notification. Opening requires
a receipt. The recipient checks the exact length and domains and recomputes every
stored column before recording the opening and emitting the message. There is at
most one output per phase. Rejected packets leave the phase unchanged. All received
traffic, including rejections, and deterministic verification work are retained.

Arrival removes the packet from the queue; only acceptance advances the
delivery phase of Section~\ref{sec:result}. An open before a receipt, for
example, is rejected, not buffered.
The recipient checks a later copy afresh in the current phase, even if the same bytes
were premature or failed verification earlier. A copy for a completed phase
is duplicate traffic only. Neither rejection nor such a duplicate advances
the delivery register or releases a pending ideal output. Delivery of a copy
cannot bypass an earlier pending send in the ordered queue.

\subsection{Ideal actions}

The simulator runs the given adversary once and forwards its quantum interaction with the
environment. It never invokes the environment. It emulates setup, parties, public queues,
phases and the interface to corrupted parties. It keeps a private log of generated proof
pairs and exposure flags.

\begin{enumerate}
\item An honest proof notification lets the simulator run the generator of
  Section~\ref{sec:proof} on the public data. For an honest receipt notification it
  samples uniform commitment columns and simulates the receipt proof. Each column
  admits either bit by Section~\ref{sec:sampler}. The open notification reveals the
  message, so the simulator draws and caches the corresponding openings by
  \eqref{eq:accept} with no shifts and enqueues them in exactly the real format.
  The proof explanation can still wait.
\item On corruption the simulator receives that party's history. It first completes
  any missing commitment tapes, reusing already sent openings exactly. It explains
  all earlier sender proofs on the supplied witnesses or reconstructed receipt
  witnesses. Replay on these classical inputs and coins gives the full sender state.
  Deterministic processing of the actual traffic reconstructs recipient state,
  including invalid packets, output history and pending phases. The simulator includes
  rejected local inputs from the supplied history and uses both records for a party
  in both roles. All corruptions share one
  transcript, so either order of endpoint corruptions is covered. Future actions of a
  corrupted party are controlled by the adversary.
\item Delivery of an honest packet releases the matching pending ideal notification
  if due. Corrupt recipients receive the emulated traffic but have no enforced honest
  output; the simulator handles their ideal notifications internally. It retains all
  corrupt sends, including suppressed or invalid ones. At a first acceptable
  initialization from a corrupt sender to an honest recipient requiring an ideal
  input, the simulator applies the rules below and the stateless extractor. As the
  corrupt sender it submits the witness for an NP proof, or the message in the
  checked opening witness for a receipt. It delivers the corresponding output then,
  consuming the internally caused notification without a second public enqueue.
  For a valid opening, subject to the consistency check below, it releases the
  matching pending open if one exists; otherwise it requests the stored record's
  open and delivers it once. Rejections and duplicates of
  completed phases cause no new ideal operation. The log retains the original
  send, each arrival and the resulting phase and output, if any.
\item At a stop, adversary actions, deliveries and corruption requests cease, with the
  same fixed silent behavior in all comparisons. The environment can continue. Honest
  local activations that are still possible use the same local validity and phase
  conventions. No later pending notification is released.
\end{enumerate}

Under the ordered suppression rule of Section~\ref{sec:result}, a pending honest initialization
predating sender corruption remains ahead of later sends and passes verification. It uses
its own ideal notification. A copy under another authenticated instance either fails
context checking or has changed \(Y\). Thus every corrupt initialization requiring a new
ideal input is a fresh pair. An already sent honest opening has the analogous pending
rule. An accepted opening from a now corrupt sender of a previously honest commitment
occurs after the simulator has learned the original message.

\subsection{Exceptional events}

The simulator checks operations in chronological order. The proof rules concern
fresh accepted pairs requiring extraction. Exposure never removes an issued
record, and the first record of an issued digest is the reference.

\begin{itemize}
\item \emph{R, repeated digest.} For an already issued \(d_0\), stop for a different
  prefix, an unchanged body with changed certificate, or different bodies with equal
  selection digest. If selection digests differ, take their first differing bit. Stop if
  the reference sender is unexposed. If exposed, stop only if this submitted opening
  differs from the exact stored list and salt at that newly required position.
  In the remaining case
  that list contains encryptions under \(K_w\) of the original valid witness, and the same
  prefix fixes the same \(Y\). The second extraction route succeeds. An identical body and
  certificate would be nonfresh.
\item \emph{S, new digest with authorization.} For a never-issued \(d_0\) stop if
  \(P_{\mathrm{all}}=1\).
\item \emph{E, new digest with a failed test.} For a never-issued \(d_0\) and
  \(P_{\mathrm{all}}=0\) stop if the extractor fails.
\item \emph{M, inconsistent opening.} At an otherwise accepted opening to an honest
  recipient stop if the supplied message differs from the one assigned at initialization.
  The assigned value is the honest input for an originally honest commitment and the
  extracted message for an originally corrupt one. An honest opening is automatically
  consistent in this transport model.
\end{itemize}

R never examines an unexposed unused opening. S and E use the locally known secret of
\(K\). M needs no unavailable message. Some of these rules stop even at extractable
proofs. Section~\ref{sec:comparisons} bounds their effect on the signed output difference.

\subsection{Direct comparison}

We first compare the ideal execution to public party behavior with the delayed
generators and all four stops. For this comparison alone we give the machine the true
classical inputs; its generator calls and disclosures obey the same
restrictions as the simulator's. Matching visible events gives equal quantum history
blocks by induction from Section~\ref{sec:result}. Honest input validity and enqueues match. The log
and queues are updated identically. On a corruption the same conditional tapes are
returned. Deterministic receipt processing and verification give the same decisions. Each
required corrupt initialization is fresh and outside the stops yields a valid ideal input.
Every delivered opening matches the assigned value outside M. Suppression and rejection
give no extra output. At a stop the same silent continuation applies to the same incoming
blocks. This proves equality of the environment bit including its actions after a stop.
The argument does not posit a common random tape for two executions of a quantum
adversary.

Section~\ref{sec:joint} changes this stopped comparison to \(J_*\) with all four rules still
in force. From this point the underlying execution is the public protocol
with the indicated sender distributions. Deleting a stop lets that public execution
proceed. Assigned private corrupt messages are unnecessary after deleting M. After also
deleting E, neither extraction row is read in the remaining public execution. This
distinction permits the key switches of Section~\ref{sec:comparisons}.

\section{Additional proof experiments}\label{sec:experiments}

The ordered service does not let a recipient reopen a completed proof phase.
To ask what happens if that recipient alters the proof after seeing the tape,
we give a quantum driver the simulated public key and an indexed service for
valid \((Y,w)\). This strong freshness experiment records \(w\) privately, passes
just \(Y\) to the generator, and on exposure supplies \(w\) for explanation and caches the
result. The driver can additionally request never-exposed simulations on syntactically
valid \(Y\) alone, including false statements. All count as issued. At any times the
driver can log classical test pairs with no extraction feedback. A pair is fresh at its
test time when that exact pair has never been issued by the service up to that time. A win
is any fresh accepted pair on which the stateless extractor fails. This covers altered
certificates and changes after complete tape exposure.

The monitor outputs one on the first R, S or E event on a fresh accepted test pair
and zero if none occurs. A win in the original experiment implies such an event by
Section~\ref{sec:uc}, because the only continuing R case uses a previously exposed valid
witness. The first-event probability is the monitor's output probability by equality of
the pre-event histories. After the comparison of Section~\ref{sec:joint}, we delete E and S,
change unused lists and prefixes, and delete R as in Section~\ref{sec:comparisons}, with the monitor
continuing past deleted events. There is no M. The final monitor is identically zero. This
bounds the win probability by the right side of \eqref{eq:bound} with its own
single-execution reduction. The oriented difference here is the initial
monitor's stop probability minus zero, not an equality between failure
and stopping. The monitor also stops on some extractable pairs.

In the separate adaptive proof-and-tape comparison the driver receives either the real
setup and ordinary proofs or the simulated setup and delayed generators, on valid chosen
\((Y,w)\) with later exposures. There are no test responses or stops. The comparison of
Section~\ref{sec:joint} is followed by the changes to unused lists and prefixes and the
restoration of real setup below. The driver may perform any public local computations.

The event is that this driver's final measurement outputs one. Orient the
difference as simulated minus real and bound its absolute value by the right
side of \eqref{eq:bound} with a separate decision algorithm. Neither experiment
uses the UC environment bit as its event.

\section{Signed comparisons in execution order}\label{sec:comparisons}

The stops depend on private information that a decision algorithm may lack.
We remove each stop while that information is still available, working from
ideal to real. For a computational change with LWE at the earlier endpoint,
the driver runs the indicated execution with the embedded matrix and returns
its bit. With uniform at the earlier endpoint it returns the complement. This
gives the oriented difference as \(g\) up to the per-column clipping cost of
Section~\ref{sec:parameters}. Statistical changes are bounded in either direction by
Section~\ref{sec:result}.

\subsection{Deleting a stopping rule}

Let \(p_{\mathrm{on}},p_{\mathrm{off}}\) be the output probabilities with one rule active or
deleted, with other active rules unchanged. Any common sequence of distribution
changes in the two machines gives primed probabilities. The identity
\begin{equation}\label{eq:stop}
  p_{\mathrm{on}}-p_{\mathrm{off}}
  =(p_{\mathrm{on}}-p'_{\mathrm{on}})+(p'_{\mathrm{on}}-p'_{\mathrm{off}})
  +(p'_{\mathrm{off}}-p_{\mathrm{off}})
\end{equation}
charges each change twice in opposite directions with its own continuation. At the middle
distribution the difference is zero if that event is impossible.

When the first designated event before any other stop yields a selected collision except
for guesses of total probability \(\gamma\), we use two marked bit tests. The off
computation records the first would-be event passively, without changing its continuation.
Each test returns its computation's eventual bit if that event gave a collision and
\eqref{eq:mark} passed, and zero otherwise. We denote the bits by
\(T_{\mathrm{on}},T_{\mathrm{off}}\). The second decision test uses \(1-T_{\mathrm{off}}\).

Indeed outside the event the subnormalized final histories agree. On its incoming blocks,
except for guesses, the LWE mark is set unless a challenge error exceeded \(\eta\). The
responses play no role in the history or in choosing the collision. Under LWE, subtracting
the marked off probability from the marked on probability before complementation gives
the middle difference up to \(\gamma\) and at most two sums of challenge tail charges. Under uniform
both marked probabilities are in \([0,\delta]\) by \eqref{eq:mark}. Subtracting these
differences gives
\[
  p'_{\mathrm{on}}-p'_{\mathrm{off}}
  =g(T_{\mathrm{on}})+g(1-T_{\mathrm{off}})+\text{error}
\]
with absolute error at most \(\gamma+\delta\) plus the tail charges. Conditional on an
incoming block either continuation's eventual output probability lies in \([0,1]\),
including when the environment continues after a stop. The argument compares linear
functionals of that block. It never runs both continuations on one state. The same
identity applies to the monitor of Section~\ref{sec:experiments}.

\subsection{Deleting M: inconsistent openings}

In \(J_*\) honest commitment coins and proofs are already ordinary on the actual inputs.
We no longer need the commitment trapdoor. With all rules active we replace the explaining
\(D_{\mathrm{com}}\) by uniform statistically and then by genuine on the way to the middle of
\eqref{eq:stop}. Throughout, \(Y_*\) remains an ordinary commitment to one with the same
distribution of fresh short seeds. At the middle, each assigned message has a checked short opening of the
actual vector, honestly generated or extracted. The second route in a continuing R case
also gives a checked witness. By \eqref{eq:margins} and Section~\ref{sec:sampler} there is
no conflicting opening. We can therefore return along the reverse changes without M,
for a total of two decisions.

\subsection{Deleting E: extraction after a failed test}

To see why a single failed test suffices, we change the outer local key from explaining
to extracting on both legs of \eqref{eq:stop}, two decisions per leg by
Section~\ref{sec:local}. In UC all local proofs now use ordinary
\(\mathcal{W}\) witnesses. For a never-exposed request in the extra experiment we first
change its provisional proof to an ordinary proof using \(\mathcal{A}\). The comparison
knows \(r_1\) and the signature, trace and encryption seeds of the programmed prefix. This
is the Section~\ref{sec:local} comparison on a satisfying assignment with no exposure.
We undo this change after restoring the explaining key. The predicate and decryption keys remain
local.

At the middle every accepting \eqref{eq:branches} is true. \(P_{\mathrm{all}}=0\) rules out
\(\mathcal{A}\) since \(K\) is genuine. Thus one witness opens \emph{all} test rows. Some
test fails. Equations \eqref{eq:correction}, \eqref{eq:cipher} and \eqref{eq:margins}
recover its full witness in that row. The extractor scans all rows, so E is impossible. No
decision driver switching the outer key has received its extraction trapdoor.

\subsection{Deleting S: authorization of a new digest}

With just S and R active, neither first-route decryption nor correction is needed.
We can thus change \(A\) to uniform and \eqref{eq:trace} to independent uniform matrices
on the way to the middle, as in Section~\ref{sec:authorization}. This takes one decision
and a statistical change.
A first S event now yields a verifying signature on a digest never signed so far by
decrypting the shared input positions with the local \(K\) secret. The conclusion holds
for maliciously formed columns. Prefix programming and the actual encryption of signatures
and traces are computed locally. Signatures can be used as private intermediate values in
Section~\ref{sec:signatures}. No rule prior to selection reads \(X_s\) or unused private
signing openings.

We install the tree, use paths and switch the signing local key to extracting as in
Section~\ref{sec:signatures}. The outer key is separate. Its provisional generator for any
special requests can operate on the public data throughout. The signing verifier and the
encrypted evaluations always use the current public signing key. At the middle apply the
two marked tests to the selected \(\mathsf{H}_s\) collision, charging the guesses in
Section~\ref{sec:signatures}. We reverse the changes with S deleted. The signing
tree is private to the comparison. The count is two changes of \(A\), four signing
local-key changes and two marked tests. In particular \(K\) stays genuine while S is
active.

\subsection{Unselected bank lists}

Only R remains. Its equality check after exposure compares the lists and salts
themselves, without decryption. We can therefore switch \(K_w\) to uniform, replace the
unselected lists by independent uniform columns using \eqref{eq:hash} and restore genuine
\(K_w\). This costs two decisions. The encryption seeds were private simulator data.
Exposure now gives raw column bits for every list.

The selected lists already had this uniform law. Conditional on the public entries, the
rest of the body and its resulting selection, all lists are independent uniform at
generation, followed by their conditional salt draws. They can thus be sampled before the
bank entries. Given each list, \eqref{eq:salt} is a translation of the short-seed image.
By \eqref{eq:flat}--\eqref{eq:accept} replace the uniform entries and conditional salts by
ordinary salts and computed entries. The body is then produced after this bank as common
postprocessing. This justifies the exchange despite selection being a function of the
body.

\subsection{\texorpdfstring{F\kern.015em rom signed to ordinary prefixes}{From signed to ordinary prefixes}}

R never reads the predicate or either decryption route. We first switch \(A\) to
uniform and randomize \eqref{eq:trace} statistically, then switch \(K\) to uniform.
Given the chosen digest, signature and trace, we replace the encrypted columns of \(C\)
by independent uniform columns using \eqref{eq:hash}. The honest tape for \(C\) consists
only of column bits. We can drop the signing step and encryption seeds since neither
has any remaining use.

The digest \(d_0\) is now uniform independently of \(Y,V_o,C\) given the
key and previous data at generation. Thus \eqref{eq:flat}--\eqref{eq:accept} let us replace
the programmed salt by an ordinary salt with the computed digest. This independence would
fail before removing the encrypted trace.

We restore genuine \(K\) first. While \(A\) is uniform we restore \eqref{eq:trace} by the reverse
statistical comparison, then restore genuine \(A\). These are four decisions in all. All
honest UC proof generation now uses ordinary coins. Any never-exposed additional request
still uses the provisional outer proof and dummy first ciphertexts. It too uses its bank
in the body only through the public entries.

\subsection{Deleting R: repeated digests}

On both legs of \eqref{eq:stop} we can now replace \(D_J\) by uniform statistically:
no remaining conditional opening needs its trapdoor. What the first R event reveals
depends on which part of the proof changed.

\begin{itemize}
\item Equal prefix digest but different prefixes give a collision in \eqref{eq:salt} if
  its input and salt pair changed. Otherwise the encoded prefix tuples give a collision in
  \(\mathsf{H}^*\). Different bodies with equal selection digest give a collision in
  \(\mathsf{H}^*\).
\item For an unchanged body with changed certificate use the first different checked
  opening. For a changed selection use the first differing selection bit and compare to
  the stored unused opening there. Even prior to exposure this private comparison is now
  possible at the event since the ordinary bank is already sampled. Different openings for
  the same entry give a collision in \eqref{eq:salt} or \(\mathsf{H}^*\). In the
  changed-selection case after exposure, R only stops for a difference.
\item An identical previously unused opening before exposure is a guess. Each independent
  salt has point mass \(B^{-m_h}2^{-h}\) with \(m_h=256h\). Even for an empty list, the
  opening has at most that mass. Its only influence until publication or exposure is
  through the \(h\)-bit entry. In the guessing experiment for that position quit if the
  entry's opening is used before the guess, including selection for the original
  certificate. The Section~\ref{sec:signatures} bound gives \(B^{-m_h}\) per position and
  \(2hQ B^{-m_h}\) overall. A candidate is chosen before the private comparison.
\end{itemize}

Both outer matrices occupy disjoint top-column blocks of the \emph{same} challenge.
Only the selected collision enters \eqref{eq:mark}, with the two marked tests of
\eqref{eq:stop}. This deletes R, also for changed proof bytes on a simulated false
statement in the additional experiment.

\subsection{Restoring the real setup}

With no stops left we restore the extracting outer key in two decisions. While
\(D_{\mathrm{com}}\) is still explaining, we change \(Y_*\) from a short commitment to one to a
short commitment to zero through a uniform column, at cost at most \(2\cdot2^{-10L}\) at a good
key. The old seed is unused. Finally we change \(D_{\mathrm{com}}\) to uniform statistically and
to genuine in one decision. The resulting public execution is real. The monitor of
Section~\ref{sec:experiments} needs no such restoration since its bit is already zero.

\subsection{Private information required by the comparisons}

Table~\ref{tab:dependencies} summarizes why each driver can implement its
own endpoint without receiving the secret of the matrix embedded from the
challenge. A collision mark affects only the final output bit. In particular
the challenger never supplies a second copy of the incoming quantum state.

\begin{table}[htbp]
\centering
\small
\caption{Dependencies in generation and in the signed comparisons.}
\label{tab:dependencies}
\medskip
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Step & Information available to the driver \\
\midrule
Fix the prefix & Choose the digest, sign and encrypt, then invert the salted hash. \\
Delete M & Ordinary openings on the actual inputs replace commitment inversion. \\
Delete E & Use satisfying assignments and keep both decryption routes local. \\
Delete S & Keep \(K\) genuine. Use signing paths, then mark one selected collision. \\
Bank lists & After E, the comparison can switch \(K_w\) without reading its secret. \\
Prefix & After E and S, neither corrections nor predicate secrets are needed. \\
Delete R & Compare an altered selection to the stored unused opening, separating collisions, guesses and successful extraction. \\
Restore setup & All secret-dependent stops have been removed. \\
Combine gaps & Apply \eqref{eq:stop} to probabilities and choose one driver before interaction. \\
\bottomrule
\end{tabularx}
\end{table}

\noindent\begin{minipage}{\linewidth}
\small
\emph{Crosswalk for Tables~\ref{tab:dependencies} and~\ref{tab:signs}.}
Number only signed entries, in order. The letters on the two sides of an
arrow are the active stops at the two endpoints; \(0\) means none.
For a deletion the path goes to the indicated center with the rule on and
returns in reverse with it off. All other components persist. A return
compares probabilities, not two runs of the same state. Upright S is a stop,
not the resource \(S\); \(K\) below is the encryption key, not the loss 32.
\par\smallskip
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}l l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.29\linewidth} l@{}}
\toprule
Row / tests & Stops & Path in decision order & Private access boundary & Charges \\
\midrule
J / none & RSEM\(\to\)RSEM & Stopped ideal to \(J_*\); same signed prefixes.
 & True inputs for comparison only; last commitment inversion and corrections.
 & C X \(L_1\) \\
M / 1--2 & RSEM\(\to\)RSE & \(D_{\rm com}\) explaining via uniform to genuine and back; \(Y_*\) stays one.
 & No inversion; last use of assigned corrupt messages in M.
 & C \\
E / 3--6 & RSE\(\to\)RS & Outer \(D\), then shifted group to extracting; group then \(D\) back.
 & Both rows local until E ends. Special requests use \(\mathcal A\) on the two legs.
 & H \(L_2^*\) \\
S / 7--14 & RS\(\to\)R & \(A\) out; tree paths; signing \(D\), group; marks 10--11; reverse group, \(D\), paths, \(A\).
 & Read genuine \(K\) for S. Signing extractor local at marks only.
 & X H T \(L_4\) \\
Bank / 15--16 & R\(\to\)R & \(K_w\) out and back around unused lists; then ordinary bank salts.
 & R compares lists and salts, never the \(K_w\) secret.
 & B X \\
Prefix / 17--20 & R\(\to\)R & \(A\) out, traces uniform, \(K\) out; ordinary columns and salt; restore \(K\), traces, \(A\).
 & No predicate read. Drop signing and seeds before exchanging the prefix salt.
 & P X \\
R / 21--22 & R\(\to0\) & \(D_J\) to uniform and back; mark one outer collision, on then off.
 & Last inversion ended at prefix. Read unused opening privately at event.
 & B T \\
Restore / 23--25 & \(0\to0\) & Outer \(D\), group to extracting; \(Y_*\) via uniform to zero; \(D_{\rm com}\) to genuine.
 & Old one-seed unused; only public behavior remains.
 & H C \\
\bottomrule
\end{tabularx}
\par\smallskip
Out means genuine to uniform. At each marked center use the on bit and
the complemented off bit. The final column indexes the statistical charges
in Section~\ref{sec:loss} besides ordinary decision clipping; the star applies
only to never-exposed requests in the monitor.
\end{minipage}

\section{Resources, loss and one execution}\label{sec:loss}

The comparisons use different parts of a challenge, but the driver runs
only one of them. A common length in columns suffices. With \(M,L,m\) at \(n+1\), it is
\begin{equation}\label{eq:columns}
  c=1+M+D_sL+m+\rho(16h+h+257h).
\end{equation}
A local switch uses \(M\) or \(D_sL\) columns, and the large encryption and evaluation
keys each use \(m\). The outer collision embedding needs \(\rho(8h+h+257h)\) top columns,
the signing one \(\rho\,8h\). Unused columns are ignored. In particular \eqref{eq:trace}
uses a locally sampled binary matrix per secret bit and just one embedded \(A\). Only a
single selected comparison is implemented.

\paragraph{Execution bounds.}
We follow the interactive resource convention in
Section~\ref{sec:result}: every ideal commitment notification contributes
the declared message length even before the value is disclosed.
Fix a worst-case polynomial bound \(Q\) on the number of issuances for these
machines, including any never-exposed requests. The
online simulator has no such parameter. We require \(S\ge2+n+c+Q\) large enough to include,
in addition, the following total counts for any one comparison execution, including the
comparison's private preparations and both possible local layouts when estimating sizes.

\begin{itemize}
\item Count bit and qubit lengths, gates, input lengths, stored and transmitted arrays,
  raw coins including capped attempts, circuit variables, predicates, masks and
  coordinates, cells, columns, bank positions, tree nodes, activations and records
  checked.
\item Count kernel calls, trials, integer draws, and the operations for all integer
  counts, all public and private programs, and repeated scans. For exact draws used
  only in the proof, charge the counts of their capped implementations. The \(Q\) presampled banks can be
  included in this bound even in games that do not use them.
\end{itemize}

We take a common polynomial maximum over all input branches of the stated size
and all drivers for the fixed comparison. We include private tree and bank
preparation and bound both continuations of every stop separately, including
passive marking and any interaction after silence. This is not a bound inferred
from a realized transcript or supplied to the online simulator. A padded bound
on total operations plus all these counts suffices. For \(Q>2^\rho\),
the additive term in \eqref{eq:bound} already exceeds one. In that case run an ordinary
execution once and output a constant bit, with no tree; the retry premise is
impossible. This case also bounds both additional experiments trivially.
The tree argument, the 25 decisions and the selector calculations below apply
only for \(Q\le2^\rho\). On that branch only the nodes
counted in Section~\ref{sec:signatures} are needed. All other loops are polynomial by
Sections~\ref{sec:result}--\ref{sec:proof}. The verifier circuit depth or gate count
multiplies time and size but no exponent in \eqref{eq:margins}. Neither \(Q\) nor \(S\)
occurs in the CRS. The bounds permit a uniform driver for each fixed polynomial machine
specification.

\subsection{Statistical accounting}
Each row of the comparison table has additive allowance \(D_{\mathrm{err}}=2^{12} S^3\delta\).
The costs come from sampling, local proof comparisons and the private tests.

\begin{itemize}
\item Each column charge from clipping, \eqref{eq:hash} with \(m\) input bits,
  \eqref{eq:trapdoor}, \eqref{eq:trace}, the root replacement, each key exception of
  \eqref{eq:flat}, flat marginal, wide conditioning or clipping tail, parity replacement,
  support repair, capped trial sequence and capped integer draw is at most \(\delta\) per
  unit counted, splitting the two parity changes. The exception of a reused key is counted
  once per comparison of the corresponding statistical laws. Fixed-key errors summed over
  adaptively used columns are bounded before averaging as in Section~\ref{sec:result}.
\item For a local comparison, table cells contribute at most \(S\delta\) in flat
  marginals. The variable changes in \eqref{eq:posterior} contribute at most
  \(S(4+2S)\delta\) including both mask tail sums. Conditioning, clipping, key exceptions,
  inverse sampling caps and integer draws contribute at most \(8S\delta\) more, counting
  all calls in that comparison. Thus \(32 S^2\delta\) suffices for one direction summed
  across all calls. A change of witnesses uses two such bounds.
\item A marked difference costs at most \((2c+1)\delta\) beyond guesses. The two guessing
  bounds together are at most \((1+4hQ)\delta\), with \(h\le c\). Matrix switches charge
  at most \(c\delta\) each. For marked tests the challenge tails are already
  in the mark bound.
\end{itemize}

\paragraph{Charge partition.}
In the crosswalk \(L_j\) reserves \(j\) local proof directions, each summed
over all its calls: one for J, one per leg for the special E comparison,
and two per leg for the signing witness change in S. Matrix clipping is
separate, at most eight decisions per row. For the remaining costs use
the following disjoint slots, leaving unused slots empty.
\begin{itemize}
\item C covers commitments and \(Y_*\), B the bank salts and public \(D_J\),
  P the prefix salt, X the encrypted lists, columns, traces and delayed
  tapes. For each family on each of at most two legs reserve five sums:
  public key distance or exception, marginal replacement, tails or support
  repair, inverse trial exhaustion, and bounded integer draws. This gives
  \(4\cdot2\cdot5=40\) slots. In X charge parity replacement to the marginal
  and repair separately. In C count both marginals through uniform.
\item H reserves one public local-matrix distance per leg (outer or signing).
  For T reserve two root changes, separate signing and outer guess bounds
  and separate signing and outer mark remainders. R uses no root change.
  These are at most \(2+2+2+2=8\) more slots.
\end{itemize}
Each of these \(48<64\) sums is at most \(8 S^2\delta\): counted units cost
at most \(\delta\) apiece, allowing both marginals or both parity costs,
and \(h\le c\le S\), \(Q\le S\) cover the guess and mark bounds. Even rounding
up to 64 sums, a row costs at most
\((4\cdot32+8+64\cdot8)S^2\delta=648S^2\delta\), less than \(D_{\mathrm{err}}\).

\subsection{The signed selector}
A \verb|+| denotes an LWE-first comparison using the ordinary bit;
a \verb|-| denotes a uniform-first comparison using its complement.
Table~\ref{tab:signs} lists the decisions from top to bottom and within each
row from left to right. For example, deleting S uses the outward switch of \(A\), two
signing-key switches, the two marked tests and the three reverse switches.
The empty string denotes a purely statistical transition.

\begin{table}[htbp]
\centering
\small
\caption{Decision order from ideal to real. Each sign specifies one driver;
constant outputs complete the five-bit selector.}\label{tab:signs}
\medskip
\begin{lrbox}{\signorder}\verb|['', '-+', '--++', '+--+-++-', '+-', '++--', '+-', '---']|\end{lrbox}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcrr@{}}
\toprule
Oriented transition & Signs & Entries & Additive allowance \\
\midrule
Ideal to ordinary tapes in \(J_*\) & \verb|''| & 0 & \(D_{\mathrm{err}}\) \\
Delete M & \verb|-+| & 2 & \(D_{\mathrm{err}}\) \\
Delete E & \verb|--++| & 4 & \(D_{\mathrm{err}}\) \\
Delete S & \verb|+--+-++-| & 8 & \(D_{\mathrm{err}}\) \\
Unselected lists and bank salts & \verb|+-| & 2 & \(D_{\mathrm{err}}\) \\
Signed prefix to ordinary prefix & \verb|++--| & 4 & \(D_{\mathrm{err}}\) \\
Delete R & \verb|+-| & 2 & \(D_{\mathrm{err}}\) \\
Restore real setup & \verb|---| & 3 & \(D_{\mathrm{err}}\) \\
\midrule
Signed decisions & & 25 & \(8D_{\mathrm{err}}\) \\
Constant output padding & & 7 & 0 \\
Selector total & & 32 & \(8D_{\mathrm{err}}\) \\
\midrule
\multicolumn{4}{c}{\usebox{\signorder}} \\
\bottomrule
\end{tabular*}
\end{table}

Write \(g_i\) for the signed gaps in this order, with complements as prescribed in
Section~\ref{sec:comparisons}. By telescoping \eqref{eq:stop} and the other transitions,
\begin{equation}\label{eq:sum}
  \left|p_{\mathrm{ideal}}-p_{\mathrm{real}}-\sum_{i=1}^{25}g_i\right|
  \le 8D_{\mathrm{err}}.
\end{equation}
Before starting, \(\mathcal{B}\) samples five independent fair bits and selects one of the
32 entries. It runs only that driver with the given single auxiliary state and challenge.
On padding it runs the ordinary interaction once and ignores its output.

For either challenge law the output probability is the average, so
\(32g(\mathcal{B})=\sum_{i=1}^{25}g_i\). Only now do we take absolute values.
Since \(8D_{\mathrm{err}}\le 2^{20} S^3\delta\), this proves \eqref{eq:bound}.

For the monitor (no M), J, E, S, Bank, Prefix and R (entries 3--22) give
20 terms from stop to zero. For the proof-and-tape bit (no stops), J, Bank,
Prefix and Restore (15--20 and 23--25) give nine from simulated to real.
The signs and allowances stay the same, but the events and continuations
are those of Section~\ref{sec:experiments}. Padding adds 12 and 23 zero outputs,
respectively. On padding or for \(Q>2^\rho\), the driver runs the initial simulated
monitor (allowing false requests) or the real proof-and-tape experiment,
respectively, once and discards its bit.
All additive terms vanish faster than any inverse polynomial for polynomial
\(S\), since \(\rho\ge(1+\log_2 n)^2\).

\paragraph{What is exact.}
The averaging identity has no rounding or sign-selection error. The
statistical allowance in \eqref{eq:sum} remains: it includes, for example,
the change from unmodified challenge errors to clipped setup errors and
the bounded sampling trials. Its scale is \(2^{-\Theta(\log^2 n)}\) rather
than the \(2^{-n}\) of version 1.0.0~\cite{PW}. The bound may be vacuous
at small dimensions and does not recommend concrete parameters.

\begin{corollary}[Pure multiplicative bound above the statistical threshold]
\label{cor:threshold}
Let \(\Gamma=|p_{\mathrm{ideal}}-p_{\mathrm{real}}|\) and
\(\varepsilon=2^{20}S^3\delta\). There is a single-execution driver
\(\mathcal{B}_{\mathrm{retry}}\), independent of the value and sign of the gap,
such that
\[
  \Gamma\ge\varepsilon \quad\Longrightarrow\quad
  \Gamma\le 32\,\operatorname{Adv}^{\mathrm{LWE}}_{n,q}
  (\mathcal{B}_{\mathrm{retry}}).
\]
\end{corollary}

\begin{proof}
The seven padding entries leave room to increase the weight of every signed
comparison equally. If the first five bits select padding, the selector draws
five fresh bits once and uses the resulting entry in the same table, even on padding.
Both choices precede the interaction; no driver is run twice. Each signed
entry has probability \(1/32+(7/32)(1/32)=39/1024\), and the remaining
probability \(49/1024\) contributes zero gap. Thus, under the premise,
\[
  32\,|g(\mathcal{B}_{\mathrm{retry}})|
    =\frac{39}{32}\left|\sum_{i=1}^{25}g_i\right|
    \ge \frac{39}{32}\left(\Gamma-\frac{\varepsilon}{32}\right)
    \ge \frac{39\cdot31}{32^2}\Gamma \ge \Gamma .
\]
The first inequality uses \eqref{eq:sum} and
\(8D_{\mathrm{err}}=\varepsilon/32\). If \(Q>2^\rho\) the premise is
impossible, and the constant driver described above suffices.
\end{proof}

For polynomial resources this covers any inverse-polynomial distinguishing
gap at sufficiently large dimensions. It does not eliminate the statistical
threshold: for smaller gaps the general guarantee is \eqref{eq:bound}.

\paragraph{Finite checks.}
The invocation \verb|python3 -I -B -W error verify.py| checks parameter inequalities,
small conditional distributions and tape counts, selected paths, delivery
examples and the selector arithmetic with the signs in Table~\ref{tab:signs}.
These finite checks neither instantiate the asymptotic setup nor establish
the assumption or formally verify the UC theorem.

\newpage
\section{Matched alternative for out-of-order delivery}\label{sec:delivery}

A proof sent before corruption may still be pending when a later packet
from the same sender arrives. If the later packet can overtake it, the
recipient may accept a different initialization first. Our result for this
transport requires a matching change to the ideal service; it does not apply
to the unchanged ordered service.

Endpoints remain authenticated and suppression is still possible. After sender
corruption and \emph{before} delivery of the proof or receipt, the ideal service allows
withdrawal of the pending initialization and dependent open and replacement by a new
valid input. A delivered record is immutable. There is no eventual-delivery requirement.

\begin{samepage}
In this variant any queued packet can be presented next. Discarding a
premature open consumes only that arrival: it neither opens the record nor
cancels its ideal notification. The latter may wait forever. A later
copy is tested anew against the delivered receipt, if any. A duplicate after
completion still gives no output. Only withdrawal cancels the outstanding
initialization and its dependent open together, returning the issue phase to
empty for replacement. It does not undo leakage, erase history or recall real
packets. An old packet arriving later faces the current delivery phase.
\par\end{samepage}

The simulator retains issued pairs even on withdrawal. An honest initialization
delivered first uses its pending notification. If the first accepted statement from
a now corrupt sender equals its pending honest statement, the same notification
applies. For a commitment the original message remains assigned because the vector
is identical. This covers both an exact replay and a different proof of the same
statement. A different statement gives a fresh pair by context and the single honest
initialization per instance. The simulator follows the rules of Section~\ref{sec:uc},
withdraws the old pending record and its dependent open and submits the extracted
input on that delivery. With no pending record it proceeds as before.

After a receipt, M checks every accepted opening against the assignment of the
\emph{delivered} record, even for an old honest packet arriving after replacement. In
the latter case the sender has been corrupted and the simulator knows the new assignment.
A valid matching real open consumes a pending ideal open once, or, if none
was issued for this record, triggers its first ideal open and delivery. Corrupted
recipients and rejected or out-of-phase packets use the same traffic emulation as before.
Each assignment in the middle game of M still has a checked opening of the delivered
vector. All private-key dependencies in Section~\ref{sec:comparisons} are unchanged.
Thus the same straight-line extraction and tape reconstruction give \eqref{eq:bound}
without erasures at the same modulus. The argument depends on authentication and
on the rule that even after sender corruption a replacement cannot displace a
delivered record.

\pdfbookmark[1]{Author contributions and use of AI}{contributions}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\pdfbookmark[1]{References}{references}
\linespread{1.19}


\begin{thebibliography}{99}
\small
\raggedright
\setlength{\itemsep}{3pt}

\bibitem{Canetti}
Ran Canetti.
\href{https://doi.org/10.1109/SFCS.2001.959888}{Universally composable security:
A new paradigm for cryptographic protocols}.
\emph{FOCS 2001}, pp.~136--145.
\href{https://eprint.iacr.org/2000/067}{IACR ePrint 2000/067}.

\bibitem{CC}
Ran Canetti and Megan Chen.
\href{https://doi.org/10.1007/978-3-032-12290-2_21}{Universally composable succinct vector commitments and applications}.
\emph{TCC 2025}, LNCS 16271 (2026), pp.~642--674. Online December 5, 2025.
\href{https://eprint.iacr.org/2025/1103}{IACR ePrint 2025/1103}.

\bibitem{CF}
Ran Canetti and Marc Fischlin.
\href{https://doi.org/10.1007/3-540-44647-8_2}{Universally composable commitments}.
\emph{CRYPTO 2001}, LNCS 2139, pp.~19--40.
\href{https://eprint.iacr.org/2001/055}{IACR ePrint 2001/055}.

\bibitem{CLOS}
Ran Canetti, Yehuda Lindell, Rafail Ostrovsky and Amit Sahai.
\href{https://doi.org/10.1145/509907.509980}{Universally composable two-party
and multi-party secure computation}. \emph{STOC 2002}, pp.~494--503.
\href{https://eprint.iacr.org/2002/140}{IACR ePrint 2002/140}.

\bibitem{CSW20}
Ran Canetti, Pratik Sarkar and Xiao Wang.
\href{https://doi.org/10.1007/978-3-030-64840-4_10}{Efficient and round-optimal oblivious transfer and commitment with adaptive security}.
\emph{ASIACRYPT 2020}, LNCS 12493, pp.~277--308.
\href{https://eprint.iacr.org/2020/545}{IACR ePrint 2020/545}.

\bibitem{CSW22}
Ran Canetti, Pratik Sarkar and Xiao Wang.
\href{https://doi.org/10.1007/978-3-031-22966-4_16}{Triply adaptive UC NIZK}.
\emph{ASIACRYPT 2022}, LNCS 13792, pp.~466--495. Online January 30, 2023.
\href{https://eprint.iacr.org/2020/1212}{IACR ePrint 2020/1212}.

\bibitem{CW}
Jeffrey Champion and David J. Wu.
\href{https://doi.org/10.1007/978-3-031-38545-2_2}{Non-interactive zero-knowledge from non-interactive batch arguments}.
\emph{CRYPTO 2023}, LNCS 14082, pp.~38--71.
\href{https://eprint.iacr.org/2023/695}{IACR ePrint 2023/695}.

\bibitem{GOS}
Jens Groth, Rafail Ostrovsky and Amit Sahai.
\href{https://doi.org/10.1007/11761679_21}{Perfect non-interactive zero knowledge for NP}.
\emph{EUROCRYPT 2006}, LNCS 4004, pp.~339--358.
\href{https://eprint.iacr.org/2005/290}{IACR ePrint 2005/290}.

\bibitem{PWCoherent}
Qian Peng and Peiwei Wu.
Coherent Signing, IND-qCCA2 Encryption, and Tight Simulation-Extractable NIZK from Plain LWE.
Version 1.0.0, January 2, 2027.
\href{https://doi.org/10.5281/zenodo.25901828}{doi:10.5281/zenodo.25901828}.

\bibitem{HSS}
Sean Hallgren, Adam Smith and Fang Song.
\href{https://doi.org/10.1007/978-3-642-22792-9_23}{Classical cryptographic protocols in a quantum world}.
\emph{CRYPTO 2011}, LNCS 6841, pp.~411--428.
Full version: \href{https://doi.org/10.1142/S0219749915500288}{\emph{International Journal of Quantum Information} 13(4), 1550028, 2015};
\href{https://arxiv.org/abs/1507.01625}{arXiv:1507.01625};
\href{https://eprint.iacr.org/2015/687}{IACR ePrint 2015/687}.

\bibitem{LP}
Chuhan Lu and Nikhil Pappu.
Notions of quantum reductions and impossibility of statistical NIZK.
\href{https://eprint.iacr.org/2024/1847}{IACR ePrint 2024/1847}, 2024.

\bibitem{LR}
Anna Lysyanskaya and Leah Namisa Rosenbloom.
\href{https://doi.org/10.1007/978-3-032-06754-8_3}{Adaptive UC NIZK for Practical Applications}.
\emph{LATINCRYPT 2025}, LNCS 16129 (2026), pp.~76--108. Online October 2, 2025.
\href{https://eprint.iacr.org/2022/1484}{IACR ePrint 2022/1484}, revision of September 23, 2025.

\bibitem{MP}
Daniele Micciancio and Chris Peikert.
\href{https://doi.org/10.1007/978-3-642-29011-4_41}{Trapdoors for lattices: Simpler, tighter, faster, smaller}.
\emph{EUROCRYPT 2012}, LNCS 7237, pp.~700--718.
\href{https://eprint.iacr.org/2011/501}{IACR ePrint 2011/501}.

\bibitem{PS}
Chris Peikert and Sina Shiehian.
\href{https://doi.org/10.1007/978-3-030-26948-7_4}{Noninteractive zero knowledge for NP from (plain) learning with errors}.
\emph{CRYPTO 2019}, LNCS 11692, pp.~89--114.
\href{https://eprint.iacr.org/2019/158}{IACR ePrint 2019/158}.

\bibitem{PW}
Qian Peng and Peiwei Wu.
Tight Adaptive UC-NIZK and Commitments without Erasures from Polynomial-Modulus Plain LWE.
Version 1.0.0, January 2, 2027.
\href{https://doi.org/10.5281/zenodo.25904507}{doi:10.5281/zenodo.25904507}.

\bibitem{Regev}
Oded Regev.
\href{https://doi.org/10.1145/1568318.1568324}{On lattices, learning with errors,
random linear codes, and cryptography}.
\emph{Journal of the ACM} 56(6), article 34, pp.~1--40, 2009.

\bibitem{Unruh}
Dominique Unruh.
\href{https://doi.org/10.1007/978-3-642-13190-5_25}{Universally composable quantum multi-party computation}.
\emph{EUROCRYPT 2010}, LNCS 6110, pp.~486--505.
\href{https://arxiv.org/abs/0910.2912}{arXiv:0910.2912}, 2009.

\bibitem{WWW}
Brent Waters, Hoeteck Wee and David J. Wu.
\href{https://doi.org/10.1007/978-3-031-91134-7_1}{New techniques for preimage
sampling: Improved NIZKs and more from LWE}.
\emph{EUROCRYPT 2025}, LNCS 15604, pp.~3--33.

\bibitem{Xagawa}
Keita Xagawa.
\href{https://doi.org/10.1007/978-3-030-99277-4_3}{The Boneh--Katz transformation, revisited: Pseudorandom/obliviously-samplable
PKE from lattices and codes and its application}.
\emph{SAC 2021}, revised selected papers, LNCS 13203 (2022), pp.~47--67.
\href{https://eprint.iacr.org/2021/740}{IACR ePrint 2021/740}.
\end{thebibliography}
\end{document}